\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[protrusion=false,expansion=false]{microtype}
\DisableLigatures[-]{encoding=T1,family=tt*}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Row and column thresholds for three-zero sign patterns},pdfauthor={Robert Barritz}}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\mr}{\operatorname{mr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\rank}{\operatorname{rank}}
\newtheorem{candidate}{Candidate theorem}
\newtheorem{lemma}{Lemma}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont Row and column thresholds for three-zero sign patterns\par}
\vspace{0.8em}
{\fontsize{11}{14}\selectfont Robert Barritz\par}
{\fontsize{10}{13}\selectfont Prepared with substantive AI assistance\par}
\vspace{0.45em}
{\fontsize{10}{13}\selectfont Preprint \textperiodcentered\ Version 5 \textperiodcentered\ 6 November 2026\par}
\end{center}
\begin{abstract}
For finite sign patterns with at most three zeros in each entire column, we
give candidate sharp row and column thresholds for a real--rational
minimum-rank gap at rank three. With at most nine rows, or with at most ten
columns and arbitrarily many finite rows, real minimum rank three implies
rational minimum rank three. The prior Elkies--Solymosi ten-by-eleven
obstruction therefore makes eleven the least column count in this sparse
class. The new arbitrary-row reduction counts original zeros: either a
spanning subset of at most nine rows contains every row with three or more
zeros, and every other row is restored against the same nearby rational
columns, or exactly ten rows form a regular core and all other rows are strict.
For the exceptional core X, thirty oriented line-pair identities show that
the existing thirteen factor signs determine its full dual chirotope;
37 rational occupants then support every additional strict row. The
nine-point classification, corrected non-X strong-density theorem,
and irrational configurations are prior work. For the remaining types V,
VIII and IX, explicit characteristic-zero charts and polynomial certificates
now supply the local weak-to-strong bridge needed to apply that density theorem.
We retain the nine-row
Perles deformation, the full ten-row proof, the selected-incidence bridge
for the eleven-line obstruction, and the explicit $10\times12$ cubic
matrix with an integer rank-four witness. No full analytic density for X
is asserted.
\end{abstract}
\noindent\textbf{Assurance status.}
All principal conclusions are provisional candidate results, supported by
written proofs, exact finite checks and substantive adversarial AI examination.
Claude examined the characteristic-zero bridge at its recorded scope, with
model-family and prior-exposure limits; this is not independent human or
formal verification. The cited classifications, strong rational-density theorem and
elliptic-curve arithmetic remain imported dependencies. No human
mathematical examination or formal verification is recorded. Complete
independent verification of the load-bearing arguments is still needed before
treating the conclusions as established; the later assurance section and
support report specify the coverage and limits.

\section{The two thresholds and the proof strategy}

A \emph{sign pattern} is a matrix with entries in $\{-,0,+\}$. For an ordered
subfield $F\subseteq\R$ and a sign pattern $A$, put
\[
 \mr_F(A)=\min\{\rank M:M\in F^{m\times n},\ \sgn(M)=A\},
\]
where signs are taken entry by entry. Replacing each sign by the corresponding
integer $-1,0,1$ shows that this minimum is defined for $F=\Q$ and $F=\R$.

\begin{candidate}\label{thm:nine}
Let $A$ be an $m\times n$ sign pattern, where $m\leq9$ and $n$ is
arbitrary and finite. If every column has at most three zero entries and
$\mr_\R(A)=3$, then $\mr_\Q(A)=3$.
\end{candidate}

The $10\times12$ pattern in Candidate theorem~\ref{thm:main} has
$\mr_\R=3$ and $\mr_\Q=4$, with exactly three zeros per column.
Together the two statements give the candidate sharp row threshold:
ten is the least number of rows for a finite sign pattern with at most
three zeros per column, real minimum rank three and rational minimum rank
greater than three. Candidate theorem~\ref{all:c10} removes the row
restriction from the column boundary: for every finite $m$ and $n\leq10$,
the same three-zero hypothesis and $\mr_\R(A)=3$ imply $\mr_\Q(A)=3$.
Section~\ref{col:eleven} proves the selected-support bridge for the prior
Elkies--Solymosi eleven-line obstruction. Thus eleven is the least number of
columns for such a gap among all finite sign patterns with at most three
zeros per column. This is a minimum within that sparse class, with no bound
on the finite row count. No minimum-area result is asserted.

The rank-three case with at most two zeros per column was already proved
by Jing et al.\ \cite[Theorem 3.1]{jing} and published by Fang et al.\
\cite[Theorem 3.1]{fang}. The new issue here is retaining selected triple
incidences while approximating a prescribed signed realization.
The zero bound is also sharp at nine rows: Jing et al.'s Perles pattern
\cite[Example 4.1]{jing} uses the geometry underlying Kopparty--Rao's
earlier obstruction \cite{koppartyrao}. It is a $9\times9$ pattern with real minimum rank
three, rational minimum rank four and column zero counts
$(4,3,3,3,3,3,3,3,3)$. Thus allowing four zeros per column already fails
with nine rows. This is a known counterexample, not a new construction.
Arav et al.\ already record real--rational rank-three gaps with every
column count $n\geq9$ when the column-zero restriction is omitted
\cite[Theorem 2.9]{arav}. Thus an unqualified eleven-column minimum would
be false. The Perles example's four-zero column explains why it lies
outside the class considered here.

The main imported result is Corey--Luber's classification of nine-point
rank-three realization spaces \cite[Section 2.4, proof of Proposition 4.3
and Table 4.1]{coreyluber}, with its accompanying rational-coordinate
computation \cite{coreyluberdata}. The deduction needed here concerns
the signs of a prescribed real realization, so having some rational
realization would not suffice. Solymosi's main theorem states that every
real-realizable configuration on at most eight points has a rational
realization \cite[Theorem 2]{solymosi}. That existence statement alone
does not provide approximation near the prescribed real realization or
preserve its signs. Our local-coordinate argument, using padding when
needed, supplies the stronger information used here.
The crucial coordinate information is
that, outside eight exceptions, the reductions parametrize the entire
normalized space over $\Q$. Seven exceptions have no real points.
The remaining one, Perles' configuration, has a four-point line that an
allowed column cannot select. Releasing that line leaves enough freedom
for a rational approximation.

There are already ten-point obstructions with at most three selected
points on each line. Besides the cubic arrangement retained here,
Elkies' construction was communicated to Solymosi in 2021 as that source
reports and publicly described in arXiv v1 on 18 August 2024. It has eleven
selected triple lines \cite[Section 4 and Appendix 6]{solymosi}.
Its passage to a $10\times11$ sign pattern uses the existing point--line
correspondence \cite[Section 2]{jing}; it is not a new configuration.
We supply the full selected-support irrationality argument below. The earlier
cubic obstruction is retained because its rational exclusion is elementary
and its integer witness gives rational rank four explicitly.

The ten-column deduction uses the corrected version of Sink's work
\cite{sink}. Its analytic density theorem excludes configuration X. Rational
Zariski density alone need not meet every real sign region, so it cannot close
the signed problem. We need only one rational realization in each relevant
sign class. An exact projection calculation finds 37 such classes for X, and
each has an explicit rational witness. This finite occupancy is weaker than
analytic density and does not resolve that separate question.
The arbitrary-row step uses more than equality of a core sign matrix.
It requires the complete orientation of the ten selected line covectors.
The new line-pair calculation recovers that orientation on the entire weak
X domain from the same thirteen signs. The subsequent transfer of strict
row signs is standard sign-set and oriented-matroid mathematics
\cite[Lemma 2.3 and Theorem 2.4]{arav}\cite[Theorems 6.2.2--6.2.3]{rgz};
we include an elementary proof specialized to rank three.
The bounded source search did not find the complete sparse signed cutoff elsewhere,
but does not certify novelty or priority; the support records its limits.

For V, VIII and IX, applying strong-space density at a weak boundary point
requires a further argument. We give explicit global charts for every
admissible weak realization, certify characteristic-zero smoothness on their
admissible domains, and show that no unselected determinant vanishes on a
geometric component. This makes strong real points dense near each weak
target, where Sink's existing strong rational-density theorem applies.
It replaces the particular weak-moduli input previously used for this step;
it is an alternative proof of that local bridge, not a new arithmetic-density
theorem or a proof of the global K3 moduli statements.

\paragraph{Strategy and prerequisites.}
A rank-three factorization $M=UV$ represents rows by projective points and
columns by line covectors. Rational point approximations that retain the
selected triple incidences admit rational covectors with all prescribed
strict signs. The nine-row proof obtains these approximations from rational
coordinate reductions or the Perles deformation. For ten rows and at most
ten columns, removing a point on at most two selected triple lines reduces
to that local argument. The only remaining incidence systems are the ten
regular $10_3$ types. Explicit weak charts and Sink's corrected results handle
nine types. A global chart, a complete finite projection and rational witnesses
handle X. To remove the row bound, first count the zeros in the entire
columns, before selecting any subset of rows. The rows with at least three
zeros either lie in a spanning subset of at most nine rows, or exhaust a
regular ten-row core. In the first case, moving kernels reconstruct every
other row against the same nearby rational columns. In the second case every
added row is strict. For X, the full dual chirotope transfers all those strict
row signs to one rational occupant, without approximating the real target.
The delicate steps are the characteristic-zero weak-boundary bridge,
local approximation at every actual weak realization,
complete finite sign coverage, and control of all dual determinants rather
than only the core evaluations. They are proved below, not inferred from samples.
The intended reader knows rank factorization, projective frames and polynomial
coordinates with nonvanishing conditions; no background in K3 surfaces is
assumed for checking the stated source contracts and their use.

\section{Rational covectors with fixed zero sets}\label{sec:kernels}

The following lemma separates the sign issue from the construction of
the row points. For zero sets of size at most two, it uses the
perturbation mechanism of the two-zero theorem
\cite[Theorem 3.1]{jing}\cite[Theorem 3.1]{fang}; the added constraint
here is preserving selected collinear triples. Vectors representing
points are rows; line covectors are columns.

\begin{lemma}\label{lem:kernels}
Let $q_1,\ldots,q_k\in\R^3$ be nonzero, pairwise nonproportional
row vectors. Let $w_1,\ldots,w_n\in\R^3$ be nonzero column vectors,
each with zero set
$Z_j=\{i:q_iw_j=0\}$ of size at most three. Suppose rational row
vectors $q_i^{(s)}$ converge to $q_i$, and that every triple $Z_j$ of
size three remains collinear for all sufficiently large $s$.
Then there are rational covectors $w_j^{(s)}\to w_j$ for which
\[
 \sgn(q_i^{(s)}w_j^{(s)})=\sgn(q_iw_j)
\]
for every $i,j$ and all sufficiently large $s$.
\end{lemma}

\begin{proof}
Fix a column and let $C$ be the matrix of rows indexed by its zero set
$Z$. Its rank $r$ is respectively $0,1,2,2$ when $|Z|$ is $0,1,2,3$.
For three zero rows the nonzero covector annihilates them, so their rank
is at most two, and distinct projective points make it at least two.
The same ranks hold for $C^{(s)}$ when $s$ is large: nonzero pivot minors
persist, while the assumed collinearity bounds the triple rank above.
Nonzero representatives and pairwise distinctness also persist.

Choose $r$ independent rows of $C$ and $r$ pivot columns with nonzero
minor. After fixed row and coordinate reorderings their equation is
$Ex+Fy=0$, with $E$ invertible. The free coordinates are $y$ and
\[
 x=-E^{-1}Fy,\qquad
 K(C)=\begin{pmatrix}-E^{-1}F\\I_{3-r}\end{pmatrix}.
\]
For $r=0$ take $K=I_3$. The remaining constraint rows lie in the span
of the chosen rows, so $K(C)$ is a basis of the full kernel.
The same construction works with the same pivot nearby; its entries
are rational functions with nonzero denominator there, hence are
continuous and rational when the rows are rational.

Write the target covector as $w=K(C)c$. Choose rational vectors
$c^{(s)}\to c$ and set
$w^{(s)}=K(C^{(s)})c^{(s)}$. These covectors are rational, converge
to $w$ and satisfy every required zero exactly. Repeat for each of
the finitely many columns, including repeated or proportional columns
separately. Every originally nonzero evaluation has a strict sign;
continuity preserves it for sufficiently large $s$. Taking the largest
of the finitely many required indices gives simultaneous preservation
of the whole sign pattern. The argument uses finiteness of $n$, without
any bound on its size.
\end{proof}

\section{The nine-point coordinate input}\label{sec:charts}

We specify the imported computation carefully because its usual
smoothness and irreducibility headline does not itself imply the
rational approximation needed in Lemma~\ref{lem:kernels}.

\paragraph{The cited coordinate outcome.}
For a labelled simple connected (in the matroid sense) rank-three
matroid on nine elements
that is realizable over $\mathbb C$, choose the reference four-circuit
used in \cite{coreyluberdata}.
A four-circuit is four points with no collinear triple, so it is a
projective frame. Outside the eight exceptions in
\cite[Table 4.1]{coreyluber}, the normalized realization space over
$\Q$ reduces to a localization of a polynomial ring
\begin{equation}\label{eq:chart}
 T^{-1}\Q[z_1,\ldots,z_d],
\end{equation}
with rational reconstruction of the labelled projective points.
As derived from the implementation below, the reduction is an isomorphism
on the \emph{whole} normalized space, with all basis-minor nonvanishing
conditions retained. This general whole-space property is our deduction
from the implementation, not a theorem quoted from the paper. Seven exceptional
equations have negative discriminant and hence no real solutions.
The only real exception is Perles, whose equation is $u^2+u-1=0$.
The no-four-circuit near-pencil is handled directly below.

This is the coordinate content used from Section 2.4, the proof of
Proposition 4.3 and the published computation of \cite{coreyluber},
together with the notebook and reduction implementation
\cite{coreyluberdata}. The exhaustive zero-ideal outcome is taken from
the published proof of Proposition 4.3 and remains an imported
computational dependency. The notebook displays inclusion of the eight
listed exceptions and two successful changed-reference-frame reductions,
but no exhaustive residual count; destructuring the latter two objects
does not assert that there are only two. Neither the finite classification
nor this loop was independently replayed for this paper. The source
notebook uses \texttt{QQ}, including the two displayed changed-frame cases. The assertion used here is therefore
over $\Q$, rather than an arbitrary complex parametrization assumed
to descend to $\Q$.

\paragraph{Why the coordinate maps cover every realization.}
Initially the space has a presentation
\[
 S^{-1}\Q[x_1,\ldots,x_N]/I,
\]
where nonbasis determinants generate $I$ and basis determinants generate
the multiplicative nonvanishing conditions $S$. Send the ordered frame
to $e_1,e_2,e_3,(1,1,1)$. Every realization permits this because each
frame triple is a basis. For each further point, the coordinate used
to scale its representative to one is nonzero by a fixed basis minor.
Thus the normalization does not omit a special realization of this
matroid. Saturating $I$ by the inverted determinants also changes
neither the localized ring nor its allowed points.

The implementation eliminates $x$ using an equation $ax+b=0$ only
when $a$ is a unit of the current localization: its nonconstant factors
are already required to be nonzero. Projection forgetting $x$ and
substitution $x=-b/a$ are inverse maps on that entire space.
Substitution into an inequation retains its numerator factors, since
all denominators are already units. Substitution into an equation
may remove a factor only when it is a unit. Gr\"obner basis changes
preserve the ideal. These operations give the stated isomorphisms over
$\Q$; they do not pass to a smaller unspecified open set.

The same substitutions are made in the point matrix. Clearing a
denominator in one point representative multiplies it by a unit.
Divide by its designated nonzero normalization coordinate to recover
a canonical representative; this is again a rational function on the
same domain. Finally, an eliminated variable is absent from equations,
inequations and the point matrix after its substitution. Subsequent
substitutions use surviving variables only. The implementation's final
ambient-ring cleanup can therefore discard eliminated variables without
setting a genuine free parameter to zero. Surviving unused variables
are harmless free parameters. These semantic properties of the
statically inspected reduction explain the meaning of the reported
zero-ideal outcomes; they are not an independent execution of them.

\paragraph{The ordinary approximation argument.}
Fix any normalized real realization covered by \eqref{eq:chart}, and
let $z$ be its surviving real parameter tuple. Only finitely many
polynomials are required to be nonzero. They remain nonzero in a
small ordinary Euclidean neighborhood of $z$. Choose rational tuples
$z^{(s)}\to z$ in that neighborhood. The inverse reconstruction maps
have rational coefficients and nonvanishing denominators, so they
produce rational point representatives converging to the chosen real
representatives. Every prescribed basis and nonbasis determinant is
retained. When $d=0$ the reconstructed coordinates are already rational.
This proves approximation at every real realization in the chart,
including every real component and every strict-sign region. It is
this local statement, rather than merely the existence of one rational
configuration, that is used for signs.

\paragraph{Configurations without a frame.}
A disconnected simple rank-three configuration is either a three-point
basis or a line of distinct points together with one point off it.
Indeed the ranks of the nonempty connected components add to three,
and a simple rank-one component has only one point. In the second case
normalize the line to $z=0$ and the off-line point to $e_3$. A linear
coordinate on the line can be chosen nonzero at its finitely many
points, giving representatives $(1,a_i,0)$. Distinct rational
approximations to the $a_i$ preserve all collinearities and approach
these representatives. The three-point basis uses $e_1,e_2,e_3$.

For completeness, every connected simple rank-three configuration
does have a frame. Start with a basis triangle $a,b,c$. A point off
all three side lines gives a frame with that triangle. Otherwise,
nonvertex points $p,q$ on different sides, say $ab,ac$, give a frame
$b,c,p,q$: checking its four triples uses only that $p,q$ are not
vertices. If extra points occur on only one side, the configuration
is the disconnected near-pencil just treated. These alternatives
exhaust the spanning configurations.

\paragraph{Fewer than nine points.}
For a spanning configuration of $k<9$ distinct points, add points
one at a time off every line through two earlier points until there
are nine. A finite union of lines cannot cover $\mathbb P^2(\R)$,
so each choice is possible. No added point lies on a collinear triple
of the final configuration: later choices avoid all earlier pair
lines too. The resulting matroid is not Perles, since every Perles
point belongs to a triple line. It is real-realizable, excluding the
seven nonreal exceptions.

It is also connected. Every old point belongs to an old basis; that
basis and the first added point form a four-circuit because the new
point avoids its three pair lines. These circuits all contain the
new point and together contain every old point. Each subsequent new
point similarly forms a four-circuit with an old basis. Thus the
connected coordinate input applies. Approximate the padded
configuration rationally and then discard the auxiliary points.
They are only a proof device; no row is added to the sign pattern.

\section{The Perles exception: releasing its long line}\label{sec:perles}

The classified Perles matroid has long line $1258$ and triple lines
\begin{equation}\label{eq:perleslines}
 136,\ 179,\ 237,\ 249,\ 345,\ 389,\ 468,\ 567.
\end{equation}
Here labels denote point sets. Its frame $1234$ can be normalized to
\[
 p_1=e_1,\quad p_2=e_2,\quad p_3=e_3,\quad p_4=(1,1,1).
\]
We first show that the following normal form covers \emph{every}
real realization, with both real roots included.

Lines $136$ and $237$ give
$p_6=(t,0,1)$ and $p_7=(0,u,1)$ with $t,u\ne0$.
Each division is legitimate: a zero endpoint coordinate would identify
the point with one of the two basis points. Line $249$ gives
$p_9=(a,b,a)$, where $a\ne0$ since $p_9\ne p_2$.
Scale to $(1,v,1)$; line $179$ then gives $v=u$.
Line $345$ gives $p_5=(r,r,s)$ with $r\ne0$, and the long line
$1258$, whose equation is $z=0$, gives $p_5=(1,1,0)$.
The intersection of $389$ with $z=0$ gives
$p_8=(d,ud,0)$, where $d\ne0$ because the representative is nonzero.
Its canonical target representative is $(1,u,0)$. We use the convenient
multiple $p_8=(t,ut,0)$ for the next determinant, since $t\ne0$;
the convergence argument below returns to the canonical representative.

The determinant for $567$ is $-(t+u)$, so $t=-u$.
The determinant for $468$, with this representative of $p_8$, is
$t(1-u+ut)$. Thus
\begin{equation}\label{eq:perlesroots}
 t=-u,\qquad u^2+u-1=0.
\end{equation}
Both real roots $u=(-1\pm\sqrt5)/2$ are nonzero. We have proved
coverage of both branches, up to projectivity and nonzero point
rescalings, rather than selected one convenient real example.

Now let $t,u$ vary independently near either pair in
\eqref{eq:perlesroots}. Keep $p_1,\ldots,p_4$ fixed and set
\begin{equation}\label{eq:perlesfamily}
\begin{aligned}
 p_5&=(tu,tu,t+u),&p_6&=(t,0,1),&p_7&=(0,u,1),\\
 p_8&=(t,ut,ut+1-u),&p_9&=(1,u,1).
\end{aligned}
\end{equation}
All eight lines in \eqref{eq:perleslines} remain incident. In their
listed order, annihilating covectors are
\begin{equation}\label{eq:perlescovectors}
\begin{gathered}
 (0,1,0),\ (0,1,-u),\ (1,0,0),\ (1,0,-1),\\
 (1,-1,0),\ (u,-1,0),\ (1,t-1,-t),\ (-u,-t,tu).
\end{gathered}
\end{equation}
For $136$ and $237$ the zero coordinates suffice; for $179$ the
second coordinate equals $u$ times the third at its three points.
For $249$ the first and third coordinates agree. For $345$ the
first two agree, and for $389$ the second is $u$ times the first.
For $468$ the identity
\[
 p_8=ut\,p_4+(1-u)p_6
\]
proves incidence. For $567$, the covector
$p_6\mathbin{\times}p_7=(-u,-t,tu)$ has value
\[
 -tu^2-t^2u+tu(t+u)=0
\]
at $p_5$. Thus every asserted incidence holds identically in the two
parameters.

To obtain actual vector convergence to the canonical representatives,
divide $p_5$ in \eqref{eq:perlesfamily} by $tu$ and divide $p_8$
by $t$. These denominators remain nonzero near either root pair.
At that pair the resulting vectors are $(1,1,0)$ and $(1,u,0)$,
respectively, as in the normalized original realization. Rational
parameter pairs tending to either pair therefore give rational
representatives tending to the original ones. The other representatives
already converge as written. All points stay nonzero and distinct
in a sufficiently small neighborhood.

The four-point line is deliberately not retained. This is exactly where
the three-zero hypothesis enters: a nonzero original covector vanishing
at two of $1,2,5,8$ vanishes on their line and hence at all four,
which is forbidden. Thus no allowed column selects that line, even
through only two of its points as an exact zero set. Every allowed
three-zero column selects one of the eight retained triple lines.
Columns with zero, one or two zeros are covered by
Lemma~\ref{lem:kernels}. We need no rational density in the full
Perles realization space, only the displayed deformation preserving
the constraints an allowed column can impose.

\section{Proof of the nine-row statement}\label{sec:nineproof}

\begin{proof}[Proof of Candidate theorem~\ref{thm:nine}]
Delete zero rows and all-zero columns. From each class of identical or
opposite nonzero sign rows retain one representative and record whether
each deleted row is a copy or a negative. For either field, restriction
cannot increase minimum rank, while every realization of the reduced
pattern extends by the recorded copies, negatives and zero rows and
columns without increasing rank. Thus both minimum ranks are unchanged.
The number of zeros per surviving column has not increased. Denote
the reduced pattern by $C$, with $k\leq9$ rows.

Choose a real rank-three realization $M=UV$ of $C$, where $U$ has
three columns and $V$ three rows. Both factors have rank three.
The rows $u_i$ of $U$ are nonzero, and no two are proportional:
proportional rows would give identical or opposite sign rows of $M$.
They define distinct projective points spanning $\mathbb P^2(\R)$.
Every factor covector $v_j$ is nonzero because zero columns were removed.
Its exact zero set has size at most three.

If the row configuration is disconnected, use the elementary rational
approximations in Section~\ref{sec:charts}. If it has fewer than nine
points, the padding argument there also supplies approximations after
a projective normalization. For a connected nine-point configuration,
use the cited coordinate input unless its full matroid is Perles;
the seven nonreal exceptions cannot occur. In the Perles case use
Section~\ref{sec:perles}. In every case we obtain rational normalized
row representatives approaching the chosen real representatives,
with each original three-zero column's triple remaining collinear.
Relabelling a classified matroid only permutes labels and can be undone.

We explicitly account for the normalization and its orientations.
Using row-vector notation, write its target representatives as
\[
 q_i=d_i u_i T,\qquad w_j=T^{-1}v_j,
\]
where $T\in\operatorname{GL}_3(\R)$ and each $d_i\in\R\setminus\{0\}$.
Then $q_iw_j=d_iM_{ij}$. Record $\varepsilon_i=\sgn(d_i)$.
The canonical coordinate choices in Sections~\ref{sec:charts} and
\ref{sec:perles} give convergence of vectors, including their
representative signs. Neither $T$ nor the magnitudes of the $d_i$
need be rational.

Apply Lemma~\ref{lem:kernels} to these normalized rows and the
covectors $w_j$. A sufficiently close simultaneous rational product
has the signs of $(q_iw_j)$. Multiplying its $i$th row by
$\varepsilon_i\in\{1,-1\}$ restores exactly $C$. Restore all copies,
negatives, zero rows and zero columns to obtain a rational realization
of $A$ of rank at most three. This includes an all-zero column that
could occur in the original pattern when $m\leq3$.
Finally a rational realization is also a real realization, so its
rank is at least $\mr_\R(A)=3$. Hence $\mr_\Q(A)=3$.
\end{proof}

\section{The column bound with ten rows}\label{col:section}

The row bound has a complementary column bound.  Its exceptional case is
not settled by the published rational-density theorem: that theorem was
corrected to exclude one of the ten configurations.  We need only finitely
many matrix-sign classes, however, and explicit rational points suffice
for those classes.

\begin{candidate}\label{col:c10}
Let $A$ be an $m\times n$ sign pattern with $m\leq10$, $n\leq10$
and at most three zeros in each column.  If $\mr_\R(A)=3$, then
$\mr_\Q(A)=3$.
\end{candidate}

We prove this statement using the nine-point approximation argument above,
the classification of abstract $10_3$ configurations, corrected results of
Sink, and an exact finite real-sign calculation described fully below.
These imported classifications and moduli computations remain dependencies;
the new conclusion has candidate status.  The essential additional steps
are a deletion argument, extension from strong to admissible weak
realizations, and the finite treatment of configuration X.  No assertion of
analytic rational density for the full real realization space of X is used
or made.

\subsection{Deleting and reinserting a point}\label{col:deletion}

The proof of Candidate theorem~\ref{thm:nine} establishes the following
stronger local statement.  For at most nine distinct spanning real
projective points, and selected lines containing exactly three of them,
there are rational point representatives approaching the given
representatives after a common projective normalization and fixed nonzero
point rescalings, retaining every selected triple.  Sections~\ref{sec:charts}
and~\ref{sec:perles} prove this at every real realization.  In the Perles
case the selected lines cannot include its four-point line.  Thus the
two-parameter deformation applies at both roots, although it need not
preserve that unselected long line.  Merely having a rational realization
of some signs would not imply this local statement.

\begin{lemma}\label{col:removal}
Suppose ten distinct spanning real projective points have a finite
collection of selected lines, each containing exactly three of the points.
If some point belongs to at most two selected lines, rational point
representatives can approach a common normalization of the given
configuration while retaining all selected triples.
\end{lemma}

\begin{proof}
Delete such a point $p$.  If the nine survivors span, apply the preceding
local nine-point statement to them and the selected triples not containing
$p$.  Transform $p$ by the same fixed real projectivity; all subsequent
constructions take place in these coordinates.

If $p$ has selected degree zero, approximate its representative freely.
If its degree is one, let $q_a,q_b$ be the other points on that line.
Their rational approximations determine a rational line converging to the
target line.  Choose a covector coordinate nonzero at the target.  Choose
the other two coordinates of the point rationally near those of $p$ and
solve the line equation for the remaining coordinate.  The solution is
rational and converges to the prescribed representative of $p$.

For degree two, write the two partner pairs as $\{a,b\}$ and $\{c,d\}$.
The pairs are disjoint: two selected triples sharing two points would have
the same line and hence the same complete three-point zero set.  The two
target lines are distinct, since otherwise a selected line would contain
more than three points.  Their approximations have rational covectors
$q'_a\times q'_b$ and $q'_c\times q'_d$.  Their cross product is a
nonzero rational intersection converging projectively to $p$.  Normalize
in one fixed coordinate nonzero at $p$ to obtain vector convergence.

There is one remaining survivor-rank case.  If the nine survivors do not
span, they lie on a line and $p$ lies off it.  No selected triple can then
exist: a line through two survivors contains all nine, and a triple
containing $p$ and two survivors would put $p$ on their line.  Normalize
the survivor line to $z=0$, choose representatives $(1,\alpha_i,0)$,
and approximate the distinct $\alpha_i$ rationally.  Approximate $p$
rationally off the line.  This covers the rank-two case; rank one is
impossible for nine distinct projective points.

Nonzero representatives, distinctness and spanning persist sufficiently
near the target.  The constructions retain every selected incidence.
They impose no condition on unrelated unselected triples.
\end{proof}

Here and below one does not apply an irrational inverse projectivity to a
rational answer.  More explicitly, if normalized target rows are
$q_i=d_i u_iT$, use normalized target covectors $T^{-1}v_j$.
Their evaluations are $d_i u_iv_j$.  Lemma~\ref{lem:kernels} gives
rational approximating covectors at the rational point rows and preserves
these strict signs.  Multiplication of rational row $i$ by
$\sgn(d_i)$ recovers the original row signs.  Finitely many columns permit
one common sufficiently close approximation.  Repeated triple columns and
columns with fewer zeros are treated separately by that kernel lemma.

\subsection{Why only ten regular configurations remain}\label{col:cores}\label{col:reduction}

Delete zero rows and columns and keep one representative from each class
of identical or opposite nonzero sign rows.  Restriction and extension by
copies, negatives and zeros show that this preserves minimum rank over
each field separately.  It does not increase dimensions or column zero
counts.  In a real rank-three factorization of the resulting pattern the
row vectors are nonzero and pairwise nonproportional: proportional rows
would have identical or opposite sign rows.  They span $\R^3$.

At most nine remaining rows use Candidate theorem~\ref{thm:nine}.  With
ten remaining rows, select one copy of each distinct three-zero set of a
column.  These sets form a linear triple system: distinct triples cannot
share two points, since their lines would coincide and give at least four
zeros.  Let $e$ be its number of edges.  If a point has degree at most two,
Lemma~\ref{col:removal} and the kernel argument apply.  Otherwise
\[
 30\leq\sum_i\deg(i)=3e\leq3n\leq30.
\]
Equality forces $e=n=10$, every point to have degree three, and every
column to be one of the ten distinct triple columns.  Thus the remaining
incidence structure is a $10_3$ configuration: ten points and ten lines,
three incident lines at each point and three incident points on each line.

For such a structure $H$, an \emph{admissible weak realization} means ten
distinct spanning labelled points with the ten selected triples incident
and with no other point on any selected line.  Other unselected triples
may be collinear.  This distinction matters: Sink's strong realization
space also requires every unselected triple to be independent.  We use the
classification into types I--X with the numbering described in
Sink \cite[Section 1]{sink}, and use the pinned supporting construction
files for the exact labelled incidence lists \cite{sinkcode}.
The lists used in the explicit charts are reproduced below. The finite abstract
classification is imported, not independently regenerated here.

No admissible weak realization has four collinear points.  Indeed, if a
geometric line contains $s\geq4$ points, each selected line contains at
most one of them.  The three selected incidences at each point would
therefore require $3s>10$ distinct selected lines.  In particular these
configurations are stable for equal point weights: each point has weight
$1/10<1/3$, and each geometric line has total weight at most $3/10<2/3$.

\subsection{Strong density and a characteristic-zero weak-boundary bridge}\label{col:sink}

The external density theorem used here is Sink's corrected Theorem~1.1
in \emph{Line configurations and K3 surfaces}, arXiv:2312.07542v2,
4 March 2025: rational points are analytically dense in the strong real
realization spaces of the types other than X \cite{sink}. For X the
assertion is only Zariski density. The broader abstract does not supply
an analytic-density contract for X. We retain the whole strong-density
theorem, including its arithmetic proof, as an external premise.

The issue is that a prescribed signed realization may be weak rather than
strong. The next argument supplies precisely that boundary step for V,
VIII and IX. It uses explicit coordinates and certificates over $\Q$,
instead of importing smoothness and geometric irreducibility of the entire
stable weak moduli space. We first prove global chart coverage, then the
finite algebraic premises, and finally the local density and rational lift.

\subsubsection{Three global admissible charts}\label{r12:charts}

For $H\in\{\mathrm V,\mathrm{VIII},\mathrm{IX}\}$ use the selected triples
\begin{equation}\label{r12:triples}
\begin{array}{c|l}
\mathrm V&123,145,167,890,248,378,259,469,360,570\\
\mathrm{VIII}&123,145,167,389,580,790,278,659,430,246\\
\mathrm{IX}&123,145,167,289,480,690,578,359,270,346.
\end{array}
\end{equation}
Here $0$ denotes the tenth label, not a zero vector. In each list every
label occurs in three triples and any pair occurs in at most one.
The points $1,2,4,7$ form a frame at \emph{every} admissible weak
realization. The triples $124$ and $127$ are independent because selected
line $123$ excludes $4,7$; $147$ is independent because $145$ excludes $7$.
For $247$ use $248$ excluding $7$ in V, $246$ excluding $7$ in VIII,
and $270$ excluding $4$ in IX. Consequently normalize
\begin{equation}\label{r12:frame}
 P_1=e_1,\quad P_2=e_2,\quad P_4=e_3,\quad P_7=(1,1,1),
 \qquad P_3=(1,t,0).
\end{equation}
Distinctness of $3$ from $1,2$ justifies this representative and $t\ne0$.
The free point is $P_0=(a,b,c)$ for V and $P_9=(a,b,c)$ for VIII and IX.
It is outside selected line $123$, whose equation is $z=0$, so $c\ne0$
on the entire admissible domain. We may set $c=1$ without discarding
a boundary component.

The remaining four points are forced by the following intersections;
$(ij)$ denotes the line through points $i,j$:
\begin{equation}\label{r12:intersections}
\begin{array}{c|cccc}
 &\multicolumn{4}{c}{\text{point: defining intersection}}\\
\mathrm V&5:(14)\cap(70)&6:(17)\cap(30)&8:(24)\cap(37)&9:(80)\cap(25)\\
\mathrm{VIII}&0:(79)\cap(43)&6:(17)\cap(24)&5:(14)\cap(69)&8:(39)\cap(27)\\
\mathrm{IX}&5:(14)\cap(39)&6:(17)\cap(34)&0:(69)\cap(27)&8:(29)\cap(40).
\end{array}
\end{equation}
Each pair consists of distinct selected lines in an admissible realization.
Otherwise their distinct three-point supports would lie on the same selected
line, contradicting its exclusion of every other label. Thus every intersection
is nonzero and unique, including at weak targets with extra collinearities.

Here are compact polynomial representatives, with the abbreviations reset
in each case. For V put
\[
 A=a-b,\quad B=1-b,\quad D=at-b+1,\quad K=D-t.
\]
Then the free point is $P_0=(a,b,1)$ and
\begin{equation}\label{r12:Vpoints}
\begin{gathered}
 P_5=(A,0,B),\quad P_6=(D,t,t),\quad P_8=(0,t-1,-1),
 \quad P_9=(aA,bK,aB),\\
 f_{\mathrm V}=bDK-atA.
\end{gathered}
\end{equation}
The remaining incidence is $469$, whose ordered determinant is $f_{\mathrm V}$.
For VIII put
\[
 A=a-b,\quad B=1-b,\quad D=at-b+1-t,\quad
 u=at-b,\quad v=t-u,\quad E=BA-aD.
\]
The free point is $P_9=(a,b,1)$ and
\begin{equation}\label{r12:VIIIpoints}
\begin{gathered}
 P_0=(A,tA,D),\quad P_6=(0,1,1),\quad P_5=(a,0,B),
 \quad P_8=(1,v,1),\\
 f_{\mathrm{VIII}}=Ev+tA(a-B).
\end{gathered}
\end{equation}
The remaining incidence is $580$, whose ordered determinant is
$-f_{\mathrm{VIII}}$. For IX put
\[
 u=at-b,\quad v=t-u,\quad h=1-at,\quad k=v-tb.
\]
The free point is $P_9=(a,b,1)$ and
\begin{equation}\label{r12:IXpoints}
\begin{gathered}
 P_5=(u,0,t),\quad P_6=(1,t,t),\quad P_0=(h,k,h),
 \quad P_8=(ah,ak,h),\\
 f_{\mathrm{IX}}=avk-bh.
\end{gathered}
\end{equation}
The remaining incidence is $578$, whose ordered determinant is $f_{\mathrm{IX}}$.
These formulas are cross-product and dot-product identities: the fixed
incidence $123$ and the eight incidences in the four intersections give
nine selected identities, and the displayed residual gives the tenth.
No residual factor is cancelled. At $t=1$, V has $P_8=P_4$, VIII has
$P_0=(A,A,A)$, zero or $P_7$, and IX has $P_6=P_7$. Hence every admissible
point satisfies $t(t-1)\ne0$.

All twelve displayed points are literal iterated cross products of the
tabulated defining lines, with no common factor removed. For example, in VIII,
\[
 (P_3\times P_9)\times(P_2\times P_7)=(1,t-u,1)=P_8
\]
identically in $a,b,t$. Thus the chart's construction of $P_8$ uses no
restriction to $f_{\mathrm{VIII}}=0$ and removes no scale.

For the listed order $L=(i,j,k)$ of each selected triple define
\begin{equation}\label{r12:admissible}
 g_H(a,b,t)=\prod_{L=(i,j,k)}\ \prod_{q\notin L}
       \det(P_i,P_j,P_q),\qquad
 W_H=\{f_H=0,\ g_H\ne0\}\subset\mathbb A^3.
\end{equation}
There are $10\cdot7=70$ factors. Each is an unselected point-triple
determinant expressing a selected-line exclusion; $g_H$ imposes no
additional noncollinearity requirements beyond those exclusions.

\begin{lemma}\label{r12:global}
The coordinates above identify $W_H$ with the complete normalized
admissible weak realization space for $H$, over any characteristic-zero field.
The inverse reads $t=y_3/x_3$ and the affine coordinates $a,b$ of the free point
after its unique frame normalization.
\end{lemma}
\begin{proof}
Necessity follows from the globally valid frame, $c\ne0$, and the forced
intersections. Conversely take parameters with $f_H=0$ and $g_H\ne0$.
Each label is outside some selected triple, so a nonzero factor makes its
point vector nonzero. For each selected triple its ordered first two vectors
are independent: dependence would make all seven associated factors zero.
The selected determinant identities put its third point in their span.
Given labels $x\ne y$, a selected triple contains $x$ and excludes $y$,
since three triples contain $x$ and at most one also contains $y$.
If $P_x,P_y$ were proportional, its off-line factor would vanish.
This also covers $x$ as the third listed point, using the just-proved
independence and selected incidence. Thus all projective points are distinct.
The fixed points $1,2,4$ span, all ten incidences hold, and the seventy
exclusions give exactly admissibility.

The frame normalizer uses matrix inversion and rescaling by the three
nonzero coordinates of point $7$ in the basis $1,2,4$. Its inverse and
the parameter ratios use only proved nonzero denominators. All point
formulas are polynomial and nonzero on $W_H$. They therefore give inverse
regular constructions on their domains, not merely a generic parametrization.
No zero-vector locus, omitted $c=0$ stratum or removed scale can conceal
an admissible weak component.
\end{proof}

\subsubsection{Exact characteristic-zero algebra}\label{r12:algebra}

Write $f_H=A_Ht^2+B_Ht+C_H$. Expansion of the compact residuals gives
\begin{equation}\label{r12:quadratics}
\begin{array}{c|c|c|c}
 H&A_H&B_H&C_H\\\hline
\mathrm V&ab(a-1)&-a^2-2ab^2+3ab+b^2-b&b(b-1)^2\\
\mathrm{VIII}&a(a-1)^2&-a(b-1)(a+b-1)&b^2(b-1)\\
\mathrm{IX}&a(a-1)(a+b-1)&-ab(2a+b-3)&b(ab-1).
\end{array}
\end{equation}
These quadratics are primitive in $\Q[a,b][t]$. For V,
$\gcd(A_H,C_H)=b$ up to units, whereas $B_H(a,0)=-a^2$.
For VIII, $A_H$ depends only on $a$ and $C_H$ only on $b$, so they
are coprime. For IX none of the three linear factors of $A_H$ divides
$C_H$: substitute $a=0,1,1-b$ to obtain respectively $-b$, $b(b-1)$,
and $b((1-b)b-1)$, all nonzero polynomials.

The discriminant $\Delta_H=B_H^2-4A_HC_H$, specialized at $a=2$, is
\begin{equation}\label{r12:discriminants}
\begin{array}{c|l}
\mathrm V&b^4-14b^3+41b^2-40b+16\\
\mathrm{VIII}&4b^4-8b^3+4\\
\mathrm{IX}&4b^4-8b^3-4b^2+8b.
\end{array}
\end{equation}
Each is nonconstant and squarefree over $\Q$. The rational Euclidean
algorithm for it and its derivative ends in the nonzero constant
$-29575/529$, $-11/4$, and $9/4$, respectively; the exact remainder
sequences are supplied in the arithmetic certificate record.
If $\Delta_H$ were a square in $\Q(a,b)$, unique factorization in
$\Q[a,b]$ would make it a polynomial square over $\Q$. Its nonzero
specialization would remain a square, contradicting
\eqref{r12:discriminants}. The quadratic criterion and Gauss lemma prove
that each $f_H$ is irreducible in $\Q[a,b,t]$. Absolute irreducibility
is neither inferred nor needed below.

The smoothness certificates are rational polynomial identities
\begin{equation}\label{r12:jacobian}
\begin{aligned}
t-1&=M_0f_{\mathrm{IX}}+M_1\partial_af_{\mathrm{IX}}
              +M_2\partial_bf_{\mathrm{IX}}+M_3\partial_tf_{\mathrm{IX}},\\
t(t-1)&=N_{H,0}f_H+N_{H,1}\partial_af_H
              +N_{H,2}\partial_bf_H+N_{H,3}\partial_tf_H.
\end{aligned}
\end{equation}
The second identity applies to $H=\mathrm V,\mathrm{VIII}$.
The four multiplier polynomials in each identity are supplied as sparse
rational coefficient lists in
\nolinkurl{char0/results/algebra_IX_identity.json},
\nolinkurl{char0/results/algebra_V_identity.json}, and
\nolinkurl{char0/results/algebra_VIII_identity.json}.
A term records its three exponents in $(a,b,t)$ and its rational coefficient;
the arrays occur in the order $f_H,\partial_af_H,\partial_bf_H,\partial_tf_H$.
Their term counts are respectively $(102,118,152,59)$,
$(129,200,64,66)$ and $(5,164,170,123)$. The separate standard-library
checkers bind the literal $f_H$, differentiate it, and expand the four products
using rational arithmetic. They do not trust the certificate-producing
Gr\"obner calculation. Since $t(t-1)\ne0$ on $W_H$,
\eqref{r12:jacobian} excludes every solution there of
$f_H=\partial_af_H=\partial_bf_H=\partial_tf_H=0$, over $\mathbb C$.
Thus $W_H$ is smooth in characteristic zero.

We also need to know that strong configurations are not confined away from
some weak component. For each of the $\binom{10}{3}-10=110$ unselected
point triples $T$, let $q_{H,T}=\det(P_i,P_j,P_k)$ for its increasing order.
The finite certificate verifies
\begin{equation}\label{r12:nondivide}
                         f_H\nmid q_{H,T}\quad\hbox{in }\Q[a,b,t].
\end{equation}
There are two arithmetic routes: exact polynomial remainders over $\Q$,
and a separate standard-library calculation of $330$ modular witnesses.
The latter specializes $a,b$ to integers modulo $101$, retains $t$ as an
indeterminate, requires the specialized $f_H$ to remain quadratic, and gives
a nonzero remainder for each specialized $q_{H,T}$.
The complete lists and exact rational discriminant checks are in
\nolinkurl{char0/results/independent_modular_checks.json}.
As a small instance, for $T=012$ the witnesses are
\[
\begin{array}{c|c|c|c|c}
H&(a,b)&f_H(t)\pmod{101}&q_{H,012}(t)&\text{remainder}\\\hline
\mathrm V&(2,1)&2t^2-2t&1&1\\
\mathrm{VIII}&(2,0)&2t^2+2t&1+t&1+t\\
\mathrm{IX}&(2,0)&2t^2&1-2t&1-2t.
\end{array}
\]
Why does such a witness prove \eqref{r12:nondivide} in characteristic zero?
The integer polynomial $f_H$ has a coefficient $1$ or $-1$, hence is
primitive over $\mathbb Z$. If $q_{H,T}=f_Hr$ over $\Q[a,b,t]$, Gauss
lemma gives $r\in\mathbb Z[a,b,t]$. Reduction modulo $101$ and integer
specialization would preserve that identity, contradicting the nonzero
univariate remainder. These are polynomial nondivisibility witnesses,
not samples of real or admissible configurations and not a transfer of
finite-field smoothness to characteristic zero.

\subsubsection{From the algebra to every weak target}\label{r12:local}

We spell out the component argument because $\Q$-irreducibility alone does
not mean geometric irreducibility. Here a geometric component means an
irreducible component after base change to $\overline\Q$ (or $\mathbb C$).

\begin{lemma}\label{r12:components}
If $f\in\Q[x_1,\ldots,x_n]$ is irreducible and $q\in\Q[x_1,\ldots,x_n]$
is not divisible by $f$, then $q$ vanishes identically on no geometric
irreducible component of $V(f)$.
\end{lemma}
\begin{proof}
In characteristic zero, $f$ is geometrically squarefree. Factor it over
$\overline\Q$ into distinct irreducible factors, normalizing each leading
coefficient with respect to a fixed monomial order. Their coefficients
lie in a finite normal extension of $\Q$, and Galois acts transitively
on the factors: the normalized product over a proper orbit would be a
proper rational factor of $f$. If $q$ vanished on one component, its
irreducible defining factor would divide $q$ by the Nullstellensatz.
Rationality of $q$ makes every Galois-conjugate factor divide $q$, hence
$f\mid q$ after scalar extension and therefore over $\Q$, a contradiction.
The geometric factors stay irreducible after extension to $\mathbb C$.
\end{proof}

\begin{lemma}\label{r12:weakdensity}
For $H=\mathrm V,\mathrm{VIII},\mathrm{IX}$, strong real configurations
are analytically dense near every point of $W_H(\R)$. Rational labelled
configurations are consequently arbitrarily close to every normalized
admissible weak real target.
\end{lemma}
\begin{proof}
Take $z\in W_H(\R)$. By \eqref{r12:jacobian}, it is a smooth complex
hypersurface point and lies on a unique geometric component; an intersection
of distinct hypersurface components would make every partial derivative zero.
Complex conjugation fixes that component locally. The real implicit-function
coordinates give a real two-dimensional neighborhood of $z$, whose
complexification is a holomorphic coordinate neighborhood of complex
dimension two. Its real points form a full-dimensional totally real slice.

By Lemma~\ref{r12:components} and \eqref{r12:nondivide}, none of the
$110$ polynomials $q_{H,T}$ vanishes identically on this component.
It cannot vanish on a relatively open real box in such coordinates:
the holomorphic identity theorem in each coordinate would force vanishing
in a complex neighborhood and hence on the component. Each zero set is
therefore relatively closed with empty interior. The complement of their
finite union is dense, and $g_H\ne0$ persists after shrinking the
neighborhood. These complement points have all unselected determinants
nonzero, so are strong. This proves density at the actual weak target,
including every additional-collinearity boundary allowed by admissibility.

For the rational lift, the fixed labelled frame gives an isomorphism over
$\Q$ between the frame-open configuration locus and $\operatorname{PGL}_3$
times its normalized slice. Compare the labelled-frame construction in
\cite[Corollary 4.5]{sink}; the full domain needed here was proved directly
in Lemma~\ref{r12:global}. The maps are applying a frame projectivity
and uniquely normalizing the four frame points. Matrix inversion and
rescaling show that both are regular on this domain. The quotient by
$\operatorname{PGL}_3$ is thus precisely the normalized slice over $\Q$;
there is no additional quotient by relabelling automorphisms. This proves
both rational descent and the analytic chart topology directly, without
an imported weak-moduli smoothness or frame-cover assertion.

Now fix any neighborhood $N$ of $z$. Choose a strong real point in $N$
by the first part, then a sufficiently small strong-moduli neighborhood
whose normalized coordinates still lie in $N$. Sink's retained
Theorem~1.1 supplies a rational strong point there. The rational slice
inverse gives actual rational labelled coordinates in $N$. Choosing
successively smaller neighborhoods proves the stated approximation.
\end{proof}

Normalize each point representative in a coordinate nonzero at the target.
Selected covectors are cross products of distinct incident points; normalize
them in a fixed coordinate nonzero at the target as well. These rational
operations are continuous locally. Thus point and covector representatives
converge to the normalized targets, retaining all thirty selected zeros
and seventy strict core evaluations. One common sufficiently close choice
also preserves every member of any prescribed finite family of strict
added-row evaluations, as used in Section~\ref{all:dual}.
The row and column signs restore the original representatives exactly as
in Sections~\ref{col:deletion} and \ref{all:finish}.

This proves the local bridge needed here. It neither proves the global
weak-moduli/K3 compactification assertions of \cite[Theorem 1.2(ii)]{sink}
nor reconstructs all of its Computation~A.5. The directly inspected proof
of the retained strong-density Theorem~1.1 is the Section~2 elliptic
argument, rather than the Section~4 weak-moduli argument. Its arithmetic
remains an imported premise. For I, II, III, VI and VII the following
elementary full-domain charts give approximation directly; IV has no
admissible weak realization.

\subsection{Full weak charts for the six other types}\label{col:othercharts}

In all six types fix
\[
 p_1=e_1,\quad p_2=e_2,\quad p_4=e_3,\quad
 p_7=(1,1,1),\qquad p_3=(1,t,0),\quad t\ne0.
\]
This frame is valid at every admissible point.  A dependent frame triple
$124$ or $127$ gives a fourth point on selected line $123$; $147$
does so on $145$; and $247$ does so on $248$, or on $246$ in VII.
Distinctness of $p_3$ from $p_1,p_2$ makes both its nonzero coordinates
available for this scaling.  Every intersection used below is between
different selected lines.  Coinciding lines would have the union of their
distinct selected triples on one line, contradicting exact three-point
support.  Thus the intersection cannot disappear at an admissible point.
The selected lists are
\[
\begin{array}{c|l}
\mathrm I&123,145,167,890,248,358,269,379,460,570\\
\mathrm {II}&123,145,167,890,248,378,269,359,460,570\\
\mathrm {III}&123,145,167,890,248,368,279,359,460,570\\
\mathrm {IV}&123,145,167,890,248,368,259,379,460,570\\
\mathrm {VI}&123,145,167,890,248,378,269,579,350,460\\
\mathrm {VII}&123,145,167,289,480,690,578,359,730,246.
\end{array}
\]
The construction order follows the source files at the pinned repository
commit cited in \cite{sinkcode}.  We give the equations and excluded
factors so that no discarded weak stratum is hidden in that computation.

For I choose $p_0=(a,b,c)$ freely, and form
\[
 p_5=14\cap70,\quad p_6=17\cap40,\quad
 p_8=24\cap35,\quad p_9=26\cap37.
\]
Here $ij$ denotes the line through $p_i,p_j$.  The remaining incidence
$890$ is the Desargues identity, or follows by substituting the cross
products in $\det(p_8,p_9,p_0)$, which is identically zero.  The other
nine incidences follow from the constructions.  Conversely the selected
incidences force these intersections in every admissible realization.
This is an open rational construction in $\mathbb P^1\times\mathbb P^2$.
Choose local affine coordinates at the given parameters and approximate
them rationally; every finite distinctness and exact-support inequation
persists.

For II choose $p_9=(a,b,c)$.  Intersections give
\[
\begin{aligned}
 p_6&=(a,c,c),\quad p_5=(ta-b,0,tc),\quad p_8=(0,1-t,1),\\
 p_0&=(a(ta-b),c(ta-b),c(2ta-b-tc)).
\end{aligned}
\]
The last incidence has determinant
$\det(p_8,p_9,p_0)=a(b-ct)(b-c+ct-ta)$.
The factor $a=0$ puts $9$ on selected $248$; the last factor implies
$379$, hence puts $9$ on selected $378$.  Both are forbidden.  Thus
$b=ct$.  Also $c\ne0$, since otherwise $9$ lies on $123$.
Normalize $c=1$.  The parameters $(a,t)$ and $p_9=(a,t,1)$ give a
rational graph covering every admissible realization.

For III choose $p_0=(a,b,c)$.  The constructions give
\[
\begin{aligned}
 p_5&=(a-b,0,c-b),&p_6&=(a,b,b),\\
 p_8&=(0,b-at,b),&p_9&=(ab,b^2+(a-c)(b-at),ab).
\end{aligned}
\]
The last equation is
\[
 b(b-c)(a+b-c)-ta(a-c)(2b-c)=0.
\]
Here $a\ne0$ and $b\ne0$, since otherwise $0$ is on selected $248$
or $145$.  If $a=c$, the displayed intersection for $9$ coincides
with $0$ or vanishes; if $2b=c$, the equation forces $a=b$ and then
$5=4$.  These are inadmissible.  Hence
\[
 t=\frac{b(b-c)(a+b-c)}{a(a-c)(2b-c)}.
\]
Normalize $b=1$; this is a rational graph in $(a,c)$ through every
admissible point.

For VI choose $p_9=(a,b,c)$ and use
\[
\begin{aligned}
 p_5&=(a-b,0,c-b),\quad p_6=(a,c,c),\quad p_8=(0,1-t,1),\\
 p_0&=(a(1-t),c(1-t),2c-b-ct).
\end{aligned}
\]
The last determinant factors as
$\det(p_3,p_5,p_0)=(bt-c)(c-b-ct+ta)$.
We have $t\ne1$, since otherwise $8=4$.  Each of $a,b,c$ is nonzero:
its vanishing puts $9$ on selected $248,145,123$, respectively.
Moreover $\det(p_3,p_7,p_0)=(1-t)(c-b-ct+ta)$.
Thus the second factor would put $0$ on selected $378$, and is forbidden.
We obtain $c=bt$.  Set $b=1$ and take $(a,t)$ as free parameters.

For VII choose $p_9=(a,b,c)$ and put $D_0=b+t(c-a)$.  Then
\[
\begin{aligned}
 p_5&=(ta-b,0,tc),&p_6&=(0,1,1),\\
 p_8&=(aD_0,bc,cD_0),&p_0&=(aD_0,bc,bc+(c-b)D_0).
\end{aligned}
\]
The final determinant is
\[
 (c-b-t(c-a))\bigl(b+t(c-a-b)\bigr).
\]
The first factor is $\det(p_3,p_7,p_9)$; its vanishing would put $9$
on selected $730$.  Thus $a=c-b+b/t$.  Here $a,b,c\ne0$ by the same
selected-line tests, using $246$ for $a=0$; also $D_0=0$ would give
$8=2$.  Normalize $b=1$.  The free parameters $(c,t)$ with
$a=c-1+1/t$ cover the full admissible domain.

Finally consider IV.  Starting with $p_0=(a,b,c)$ gives
\[
\begin{aligned}
 p_6&=(a,b,b),&p_5&=(a-b,0,c-b),\\
 p_8&=(0,b-at,b),&p_9&=(a-b,t(a-c)+c-b,c-b).
\end{aligned}
\]
The final determinant is $\det(p_8,p_9,p_0)=b(a-b)(b-c)$.
The factor $b$ cannot vanish since $0$ would be on selected $145$.
If $a=b$, the point $5$ equals $4$ or its intersection vanishes.
If $b=c$, the point $0$ equals $6$.  None is admissible, proving weak
nonrealizability directly.

In each of the five rational cases the conditions on the free parameters
are finite polynomial nonvanishing conditions, including all actual
selected nonincidences and distinctness.  They define an ordinary open
neighborhood of the target.  Rational parameter approximations and the
displayed rational reconstructions therefore approximate that target.
No preservation of accidental unselected triples is required.

\section{The exceptional configuration X}\label{col:x}

The ten selected triples, in their fixed order, are
\begin{equation}\label{col:xtriples}
 123,145,167,389,280,790,578,659,430,246.
\end{equation}
The full analytic-density assertion for this type is specifically absent
from Sink's corrected theorem.  Instead we shall prove that every required
matrix-sign string in one global chart occurs at a rational point.

\subsection{A global chart for the admissible weak domain}\label{col:xchart}

The four points $1,2,4,7$ form a frame: a dependent triple would put a
fourth point on selected $123$, $145$ or $246$.  Normalize them as above.
Write $p_0=(a,b,c)$ and $p_5=(u,0,v)$.  Here $c\ne0$, because $0$
cannot lie on selected $123$; and $u,v\ne0$, because $5$ is distinct
from $1,4$.  Set $c=v=1$ and $t=u/v$.  Then $t\ne0$.
If $t=1$, the line $57$ also contains $2$, contradicting the selected
line $578$.  All these exclusions use only prescribed zeros and nonzeros.

Put
\begin{equation}\label{col:xdefs}
 L=a+(t-1)b,\qquad K=a+t(b-1),\qquad r=L-t,\qquad
 h=\frac{a-t}{1-t},\qquad F=(a-1)LK-ar.
\end{equation}
The selected intersections $17\cap24$, $40\cap12$, $65\cap70$
give $p_6,p_3,p_9$.  The line $57$ has equation
$-x+(1-t)y+tz=0$.  On selected $280$, a representative of $8$
has $x=az$.  Its $z$ coordinate is nonzero since $8$ is not on
selected $123$.  Thus the complete normalized point list is
\begin{equation}\label{col:xpoints}
\begin{array}{c|c@{\qquad}c|c}
i&p_i&i&p_i\\\hline
0&(a,b,1)&1&(1,0,0)\\
2&(0,1,0)&3&(a,b,0)\\
4&(0,0,1)&5&(t,0,1)\\
6&(0,1,1)&7&(1,1,1)\\
8&(a,h,1)&9&(t(b-1),r,K-1).
\end{array}
\end{equation}
The remaining incidence $389$ is precisely $F=0$; for example its
evaluation at $p_9$, multiplied by $t-1$, is $-F$ for the covector
in the following table.  The other nine incidences hold identically.
The line covectors, with a fixed orientation convention, are
\begin{equation}\label{col:xlines}
\begin{array}{c|c@{\quad}c|c}
123&(0,0,1)&145&(0,1,0)\\
167&(0,1,-1)&389&(b,-a,-ar/(t-1))\\
280&(1,0,-a)&790&(1-b,a-1,b-a)\\
578&(-1,1-t,t)&659&(1,t,-t)\\
430&(-b,a,0)&246&(1,0,0).
\end{array}
\end{equation}
Every construction intersection uses distinct selected lines; coincidence
would violate exact support.  Hence no admissible weak stratum was lost.

The exact domain is $F=0$ with the following thirteen factors nonzero,
in the order that will index every sign string:
\begin{equation}\label{col:13}
 a,\ b,\ t,\ t-1,\ a-1,\ b-1,\ a-b,\ L,\ L-1,\ K,\ K-1,\ r,\ a-t.
\end{equation}
To verify this assertion and the sign encoding, the complete products
in point order $0,\ldots,9$ are
\begin{equation}\label{col:xproducts}
\scriptsize
\begin{array}{c|rrrrrrrrrr}
123&1&0&0&0&1&1&1&1&1&K-1\\
145&b&0&1&b&0&0&1&1&h&r\\
167&b-1&0&1&b&-1&-1&0&0&h-1&1-b\\
389&\frac{-ar}{t-1}&b&-a&0&\frac{-ar}{t-1}&\frac{(t-a)L}{t-1}&\frac{-a(L-1)}{t-1}&\frac{(1-a)L}{t-1}&0&0\\
280&0&1&0&a&-a&t-a&-a&1-a&0&(1-a)K\\
790&0&1-b&a-1&a-b&b-a&-r&b-1&0&\frac{-(a-1)r}{t-1}&0\\
578&-r&-1&1-t&-L&t&0&1&0&0&r\\
659&K&1&t&a+tb&-t&0&0&1&h&0\\
430&0&-b&a&0&0&-bt&a&a-b&\frac{-ar}{t-1}&(a-b)K\\
246&a&1&0&a&0&t&0&1&a&t(b-1).
\end{array}
\end{equation}
All entries are computed on $F=0$.  The useful identities are
\begin{equation}\label{col:xidentities}
\begin{aligned}
 r(a+tb)&=L(K-1)\frac{a-t}{1-t},\\
 (a-1)LK&=ar,\\
 (t-1)(b-a)K&=ar(K-1).
\end{aligned}
\end{equation}
Thus the thirteen signs determine all seventy nonzero signs.  Conversely,
nonzero entries at the following line--point pairs
\[
\begin{aligned}
 &(246,0),\ (145,0),\ (246,5),\ (578,2),\ (280,7),\\
 &(167,0),\ (430,7),\ (578,3),\ (389,6),\ (659,0),\\
 &(123,9),\ (145,9),\ (280,5),
\end{aligned}
\]
force respectively the thirteen nonvanishing conditions, using already
forced $a\ne0$ and $t\ne1$ for $L-1$.  The table and
\eqref{col:xidentities} give the converse.  The zero-supports of its
ten point rows are all distinct; hence these products also ensure distinct
points.  The fixed frame ensures spanning.  Therefore this domain is
exactly the admissible weak chart, not the smaller domain requiring all
110 unselected triple determinants to be nonzero.

\subsection{The real coverage lemma}\label{col:coverage}

Let $U\subset\R^3$ be $F=0$ with \eqref{col:13} nonzero.
We next justify why a finite list of generic samples covers every strict
sign string on $U$, including those at critical fibers.

First, $U$ is smooth over the reals.  Put
$H=(a-1)LK/(ar)$, so $H=1$ on $U$ and $F=ar(H-1)$.
At a singular point all three rational logarithmic derivatives $H_x/H$
vanish; no positivity assumption on $H$'s factors is involved.  Directly,
\[
 \frac{H_b}{H}=t\left(\frac1K-\frac{t-1}{Lr}\right),\qquad
 \frac{H_a}{H}=\frac1{a(a-1)}+\frac1K-\frac{t}{Lr}.
\]
Their vanishing gives $Lr=(t-1)K=a(a-1)$.  With these equalities,
$H_t/H=(L-b-t+1)/(Lr)$.  Thus $L=b+t-1$, $r=b-1$, $K=2b-1$,
and $Lr=(t-1)K$ implies $b(b-t)=0$.  Since $b\ne0$, we have
\[
 b=t,\quad L=K=2t-1,\quad a=3t-t^2-1.
\]
Set $x=t-1\ne0$.  The remaining equality becomes
$x(2x+1)=x(1-x)(1+x-x^2)$ and yields $x(x^2-2x-2)=0$.
Hence $t^2-4t+1=0$, $a=-t$, and $(2t-1)^2=3t^2$.  But then
\[
 F=-(t+1)(2t-1)^2+t(t-1)=-t(3t^2+2t+1)\ne0
\]
over the reals, a contradiction.

As a quadratic in $b$, $F=A_2b^2+B_2b+C_2$ has
$A_2=t(t-1)(a-1)\ne0$ and discriminant
\begin{equation}\label{col:D}
 D=\bigl[a^2+(t^2-2)a-t^2+t\bigr]^2
       -4a(a-1)t^2(t-1).
\end{equation}
Indeed, with $L$ as the quadratic variable,
\[
 (t-1)F=t(a-1)L^2-
 [a^2+(t^2-2)a-t^2+t]L+at(t-1).
\]
The set $F_b\ne0$ is dense in $U$.  Otherwise a relatively open smooth
two-dimensional patch of $U$ would be contained in the smooth graph
$b=-B_2/(2A_2)$.  The equal dimensions make projection to $(a,t)$
a local diffeomorphism on that patch.  Its image would be open and have
$D=0$ throughout, impossible for the nonzero polynomial \eqref{col:D}.
At a point with $F_b\ne0$, projection to $(a,t)$ is a local
diffeomorphism by the implicit function theorem.  Any finite collection
of nonzero base polynomials has zero sets with empty interior.  It follows
that every neighborhood of every point in $U$ contains a point whose
base avoids all of them.  Taking the neighborhood small enough preserves
all thirteen strict signs.  This proves coverage of special strata by
generic sign strings without asserting that a particular special point
is rationally approximable.

For completeness, the entire projection and rational-occupancy certificate
is given in Section~\ref{col:finiteappendix}.  Its conclusion is:
\begin{lemma}\label{col:finite}
Exactly thirty-seven thirteen-factor sign strings occur on $U$.  Each
occurs at an explicitly specified rational point of $U$.
\end{lemma}

Given an arbitrary real realization of X, its normalized point in $U$
has one of these strings.  The rational point with that string has,
by \eqref{col:xproducts}--\eqref{col:xidentities}, the same seventy
matrix signs and the same thirty zeros.  Arbitrary target representatives
and line orientations differ from the normalized ones only by row and
column signs.  Apply those signs to the rational matrix, and undo any
combinatorial relabelling.  This proves rational realizability of every
signed X instance without using full-X analytic density.

\begin{proof}[Proof of Candidate theorem~\ref{col:c10}]
Condense the pattern as in Section~\ref{col:cores}.  At most nine
remaining points use the nine-row theorem; a removable tenth point uses
Lemma~\ref{col:removal}.  Otherwise the degree equality leaves one of
the ten regular types.  Types I, II, III, VI and VII use the rational
charts of Section~\ref{col:othercharts}; IV is impossible.  Types V,
VIII and IX use the precise density and rational-lift argument of
Section~\ref{col:sink}.  Type X uses Lemma~\ref{col:finite} and the
preceding sign reconstruction.  Restore condensed rows and columns.
The rational product has rank at most three; $\mr_\R(A)=3$ supplies
the lower bound.  Hence $\mr_\Q(A)=3$.
\end{proof}

\section{Removing the row bound}\label{all:section}

The ten-row statement alone cannot reconstruct additional rows: agreement
on the displayed core signs need not determine which other sign vectors
are realizable. We first isolate exactly which rows need local
approximation. In the sole remaining branch, an orientation calculation
provides the stronger information needed for all additional rows.

\begin{candidate}\label{all:c10}
Let $A$ be an $m\times n$ sign pattern, with $m$ arbitrary and finite,
$n\leq10$, and at most three zero entries in each entire column.
If $\mr_\R(A)=3$, then $\mr_\Q(A)=3$.
\end{candidate}

The inputs are the local nine-point conclusion of
Section~\ref{col:deletion}, the full weak-domain non-X arguments of
Sections~\ref{col:sink}--\ref{col:othercharts}, and the entire X chart
and finite occupancy of Sections~\ref{col:xchart}--\ref{col:coverage}.
These retain their stated imported premises and candidate verification
limits. In particular rational existence alone cannot replace the local
nine-point input, and strong-space density alone cannot replace the
non-X weak-domain argument.

\subsection{A dichotomy from the original zero budget}\label{all:budget}

Delete zero rows and columns, and retain one representative of every
class of identical or opposite nonzero sign rows and columns. Record
the signed copies for restoration. Restriction and restoration by
copies, negatives and zeros preserve minimum rank over each field
separately. Equality or opposition on retained columns extends to their
signed copies, so column condensation does not create a new row
identification; the corresponding assertion holds for rows. The bounds
on columns and their zero counts persist.

Take a real rank-three factorization $M=UV$ of this fixed reduced
pattern. Both factors have rank three. Their row vectors $u_i$ and
column covectors $v_j$ are nonzero and pairwise nonproportional within
each family: proportional vectors would give identical or opposite
sign rows or columns. Thus the projective points are distinct and
any two retained covectors are independent. All zero counts below refer
to this reduced pattern \emph{before} restricting the rows.

Let $\mathcal R$ consist of the rows with at least three original zeros, and put
$\eta=|\mathcal R|$. Counting all zeros gives
\begin{equation}\label{all:count}
 3\eta\ \leq\ \#\{(i,j):M_{ij}=0\}\ \leq\ 3n\ \leq\ 30.
\end{equation}
Hence $\eta\leq10$. Suppose $\eta\geq4$. We claim that the points of
$\mathcal R$ span rank three. If not, they lie on one projective line.
A column vanishing on two of them would vanish on all $\eta\geq4$,
contrary to the three-zero bound. Each column would therefore meet
$\mathcal R$ at most once, giving $12\leq3\eta\leq n\leq10$,
a contradiction. This proves the claim.

If $\eta\leq9$, choose an original spanning row subset $S$ containing
$\mathcal R$, of size at most nine. For $\eta\geq4$ take $S=\mathcal R$.
For $\eta\leq3$, extend its span using original rows; at most
$3-\rank U_{\mathcal R}$ additions
are needed. The largest resulting size is four, for three collinear
$\mathcal R$ points and one point off their line. Every row outside $S$ has
at most two original zeros.

If $\eta=10$, equality holds throughout \eqref{all:count}. There are
exactly ten columns, each with three zeros, all on $\mathcal R$; each
$\mathcal R$ row
has exactly three zeros; and every other row is zero-free. Two distinct
selected triple supports cannot share two points, since the lines would
coincide and have at least four zeros. Coincident supports would give
proportional covectors and were removed. Thus $\mathcal R$ is an admissible weak
$10_3$ core in exactly the sense of Section~\ref{col:cores}.
In particular this branch contains no original singleton- or doubleton-zero
column. This equality case is why only \emph{strict} added rows will be
needed in the exceptional X argument.

\subsection{Reconstructing all rows from a nearby small core}\label{all:local}

Suppose $\eta\leq9$, and use the spanning subset $S$ just selected. Apply
the local nine-point conclusion of Section~\ref{col:deletion} to
$S$ and every original column with three zeros in $S$. Each such
column has exactly those three zeros in the entire reduced pattern.
For one fixed real invertible matrix $T$ and fixed nonzero point
scalars $d_i$, this gives rational vectors
\[
 q_i^{(\nu)}\longrightarrow q_i=d_i u_iT\quad(i\in S)
\]
retaining all these triples. Set $w_j=T^{-1}v_j$. Lemma~\ref{lem:kernels}
gives rational $w_j^{(\nu)}\to w_j$ with all required zeros on $S$
and all its strict signs preserved. Keep \emph{every} original column
in this construction, including those with zero, one or two zeros in $S$.

For each omitted row take the target $q_i=u_iT$. Its original zero
set $J_i$ has size at most two. If it is empty, approximate $q_i$
rationally. For one zero, the fixed-pivot kernel construction in
Lemma~\ref{lem:kernels}, now applied to a single moving covector,
gives rational vectors tending to $q_i$ in its kernel. For two zeros
$J_i=\{j,k\}$, the covectors $w_j,w_k$ are independent. The rational
cross product $c^{(\nu)}=w_j^{(\nu)}\times w_k^{(\nu)}$ is nonzero for large
$\nu$ and converges to a nonzero $c$ spanning the row $q_i$. Fix a
coordinate $e$ with $c_e\ne0$, and take rational $r_\nu\to(q_i)_e$.
Then
\[
 q_i^{(\nu)}=\frac{r_\nu}{c_e^{(\nu)}}\,c^{(\nu)}
\]
is rational, converges to $q_i$, and satisfies both original zero
constraints exactly. Rows are written as the transposes of these
cross-product vectors when forming the matrix.

Every originally nonzero product converges to its strict target.
The pattern is finite, so one sufficiently large $\nu$ works for every
row and column against the \emph{same} rational covectors. The added
rows impose no equations on one another. Multiplying each $S$ row by
$\sgn(d_i)$ restores its original signs; omitted rows need no such
rescaling. This proves the whole small-core branch without applying an
irrational inverse projectivity to the rational answer. This branch also
subsumes the removable-point case of Lemma~\ref{col:removal}; that lemma
is not a separate input to the arbitrary-row deduction.

\subsection{The complete dual orientation of X}\label{all:dual}

In the $\eta=10$ branch, a non-X core admits rational approximation near
the normalized target by Sections~\ref{col:sink}--\ref{col:othercharts};
type IV cannot occur. For types V, VIII and IX the actual local
approximation is needed here, not merely a rational core in the same sign
class. Lemma~\ref{r12:weakdensity} supplies this target-local conclusion for
V, VIII and IX from the characteristic-zero chart certificates and the
retained strong-density theorem.
Take target added rows $x_i=u_iT$ and approximate them rationally in the
same coordinates. The selected covectors converge to $c_jT^{-1}v_j$,
where the core target rows are $d_i u_iT$, so the added-row products
converge to $c_jM_{ij}$. One common sufficiently close choice preserves
all strict products. Multiplying column $j$ by $\sgn(c_j)$ and core
row $i$ by $\sgn(d_i)$ restores every sign, as in
Section~\ref{all:finish}. Type X requires a different argument, since its rational
occupant from Lemma~\ref{col:finite} need not be near the real target.

Use the unchanged point and covector representatives
\eqref{col:xpoints}--\eqref{col:xlines} on the entire domain $U$.
Write $s=t-1$, and assign the line aliases
\[
 A=123,\ B=145,\ C=167,\ D=389,\ E=280,\ F=790,
 \ G=578,\ H=659,\ I=430,\ J=246.
\]
Here a letter subscript such as $\ell_F$ denotes the line alias;
the polynomial $F$ remains that of \eqref{col:xdefs}.
The \emph{dual chirotope} is the sign of every ordered determinant of
three line covectors, with zeros retained and labels and orientations fixed.

\begin{lemma}\label{all:dualchi}
The thirteen factor signs in \eqref{col:13} determine the full labelled
dual chirotope on $U$. Exactly ten of the $\binom{10}{3}=120$
unordered triple determinants vanish there.
\end{lemma}

\begin{proof}
Two selected lines are called incident here when their supports in
\eqref{col:xtriples} share a core point. The disjointness neighbors are
\[
\begin{array}{c|c@{\qquad}c|c}
A&F,G,H&B&D,E,F\\
C&D,E,I&D&B,C,J\\
E&B,C,H&F&A,B,J\\
G&A,I,J&H&A,E,I\\
I&C,G,H&J&D,F,G.
\end{array}
\]
Each neighbor set is independent in this graph, as direct inspection of
the listed supports shows. The graph has no triangle. Therefore every
triple of lines contains an incident pair. There are thirty incident
pairs in total. For each pair $i<j$ in the alias order,
Table~\ref{all:pairtable} gives the point $q$ and scalar $c_{ij}$ in
\begin{equation}\label{all:pairidentity}
 \ell_i\times\ell_j=c_{ij}p_q.
\end{equation}
\begin{table}[htbp]
\centering\small
\begin{tabular}{ccr@{\qquad}ccr}
\toprule
Pair&$q$&$c_{ij}$&Pair&$q$&$c_{ij}$\\
\midrule
$AB$&1&$-1$&$AC$&1&$-1$\\
$AD$&3&$1$&$AE$&2&$1$\\
$AI$&3&$-1$&$AJ$&2&$1$\\
$BC$&1&$-1$&$BG$&5&$1$\\
$BH$&5&$-1$&$BI$&4&$b$\\
$BJ$&4&$-1$&$CF$&7&$b-1$\\
$CG$&7&$1$&$CH$&6&$-1$\\
$CJ$&6&$-1$&$DE$&8&$a$\\
$DF$&9&$-\frac{ar}{sK}$&$DG$&8&$-L$\\
$DH$&9&$-\frac{L(a-t)}{sr}$&$DI$&3&$\frac{ar}{s}$\\
$EF$&0&$a-1$&$EG$&8&$-s$\\
$EI$&0&$a$&$EJ$&2&$-a$\\
$FG$&7&$r$&$FH$&9&$-1$\\
$FI$&0&$a-b$&$GH$&5&$-1$\\
$HJ$&6&$-t$&$IJ$&4&$-a$\\
\bottomrule
\end{tabular}
\caption{All thirty oriented incident-pair identities for X, with $s=t-1$.}
\label{all:pairtable}
\end{table}

The identities follow by cross products of \eqref{col:xlines}. To
illustrate the two less immediate scalar simplifications, both $D,F$
and $D,H$ meet at $p_9$, whose last coordinate is $K-1\ne0$.
The last coordinates of their cross products are $a-b$ and $a+tb$,
respectively. The identities \eqref{col:xidentities} give
\[
 c_{DF}=\frac{a-b}{K-1}=-\frac{ar}{sK},\qquad
 c_{DH}=\frac{a+tb}{K-1}=-\frac{L(a-t)}{sr}.
\]
All thirty scalars are nonzero, with signs determined by the thirteen
factors. No denominator outside the inverted factor list is used.

For a triple $\alpha<\beta<\gamma$, choose an incident pair $i<j$
and let $k$ be its remaining line. If $\epsilon$ is the permutation
sign from $(\alpha,\beta,\gamma)$ to $(i,j,k)$, then
\begin{equation}\label{all:detidentity}
 \det(\ell_\alpha,\ell_\beta,\ell_\gamma)
 =\epsilon c_{ij}(p_q\ell_k).
\end{equation}
The product table \eqref{col:xproducts} and identities
\eqref{col:xidentities}, including $h-1=(a-1)/(1-t)$, control every
nonzero evaluation by the same thirteen signs. A zero occurs precisely
when $k$ is the third selected line through $q$. In point order
$0,\ldots,9$ these ten line triples are
\[
 EFI,\ ABC,\ AEJ,\ ADI,\ BIJ,\ BGH,\ CHJ,\ CFG,\ DEG,\ DFH.
\]
Every other triple is nonzero by exact support at its forced
intersection point. Also $\det(\ell_A,\ell_B,\ell_J)=-1$, so the
line covectors span rank three throughout $U$. This proves the lemma.
\end{proof}

This is a whole-domain argument: it removes no critical fiber and adds
no restriction on an unselected primal triple. The retained exact
symbolic check covers the thirty pair identities, all hundred products,
all 120 determinant formulas and the ten zeros, with denominator support
and deliberately incorrect variants checked. A separately authored
rational-arithmetic check covers all 37 occupants. The support report
records their actual predicates and execution evidence; these are finite
checks of the displayed bridge, not a new real-census computation.

\subsection{Strict row signs from the full chirotope}\label{all:cones}

The following is a rank-three form of the standard relation between
oriented configurations and sign sets. Rational representatives in sign
cells and the full sign-set formulation appear in
Arav et al.\ \cite[Lemma 2.3 and Theorem 2.4]{arav}; chirotope,
cocircuit and covector equivalence is treated in the inspected Handbook
chapter \cite[Theorems 6.2.2--6.2.3]{rgz}. The special thirteen-factor
encoding in Lemma~\ref{all:dualchi}, rather than this general principle,
is the additional ingredient for X.

\begin{lemma}\label{all:strict}
Let $(v_1,\ldots,v_n)$ and $(v'_1,\ldots,v'_n)$ be spanning
configurations of nonzero, pairwise nonproportional vectors in $\R^3$.
If their ordered triple determinants have equal signs, or a common
reversal of all signs, then they admit the same strict row sign vectors.
If the $v'_j$ are rational, each such sign vector has a rational row
representative. Any finite collection can be represented against that
one rational configuration.
\end{lemma}

\begin{proof}
Fix desired signs $\sigma_j\in\{-,+\}$, interpreted as $\pm1$,
and put $z_j=\sigma_jv_j$. A row $x$ with $xz_j>0$ for every $j$
exists exactly when $0$ is outside their convex hull $\mathcal C$. Necessity
follows by applying $x$ to a convex combination. For sufficiency let
$p\ne0$ be the point of the compact convex hull nearest to zero.
Minimizing squared distance along each segment from $p$ to $z_j$
gives $p\mathbin{\cdot}z_j\geq\|p\|^2>0$.

If $0\in\mathcal C$, choose a positive dependence with inclusion-minimal
support $\mathcal I$. Its kernel is one dimensional. Indeed, if $\lambda>0$
on $\mathcal I$ and another kernel vector $\mu$ is not proportional to it,
orient $\mu$ to have a positive coordinate and subtract
\[
 \min_{\mu_i>0}\frac{\lambda_i}{\mu_i}\,\mu
\]
from $\lambda$. The result is nonnegative and nonzero with smaller
support, a contradiction. Thus $\mathcal I$ is a linear circuit, of size at
most four. Nonzero vectors and pairwise nonproportionality exclude
sizes one and two.

For a four-element circuit the dependence coefficients are the
alternating complementary triple determinants. All are nonzero and
their signs are determined by the chirotope. For a three-element
circuit, its vectors have rank two. Choose a configuration vector
$z_l$ outside their span, possible since the full configuration spans.
For circuit indices $i,j,k$ a coefficient vector is given by the planar
Cramer identity for $\omega(x,y)=\det(x,y,z_l)$:
\[
 \bigl(\det(z_j,z_k,z_l),\det(z_k,z_i,z_l),
             \det(z_i,z_j,z_l)\bigr).
\]
Again all three entries are nonzero, and their signs are determined
by the full chirotope. Reorienting by the prescribed $\sigma_j$
preserves the determinant comparison. A common determinant-sign
reversal reverses all coefficients together, without changing whether
they can be chosen positive. Corresponding minimal positive circuits
therefore exist in one configuration exactly when they exist in the
other. This proves equality of strict sign sets by the convex-hull
criterion.

For rational $v'_j$, each feasible strict sign vector defines a
nonempty open cone in $\R^3$. A rational point of that cone exists by
density of $\Q^3$. Choose each requested row in its own cone against
the same $v'_j$. This proves the final assertion.
\end{proof}

\subsection{Gauges, restoration and the conclusion}\label{all:finish}

\begin{proof}[Proof of Candidate theorem~\ref{all:c10}]
The dichotomy of Section~\ref{all:budget} is exhaustive. The
$\eta\leq9$ branch is proved in Section~\ref{all:local}. For $\eta=10$,
the non-X branch uses the local approximation described at the start
of Section~\ref{all:dual}. It remains to reconstruct a core of type X.

After combinatorial relabelling, its actual target representatives
and the normalized ones satisfy, for one fixed real invertible $T$,
\[
 p_i=d_i u_iT,\qquad \ell_j=c_jT^{-1}v_j,
 \qquad d_i,c_j\ne0.
\]
The normalized core signs are
$\sgn(d_i)\sgn(c_j)\sgn(M_{ij})$.
By Lemma~\ref{col:finite}, one rational occupant of $U$ has the
target's thirteen factor signs. Its rational $p'_i,\ell'_j$ have
the same core products by \eqref{col:xproducts} and the same full
dual chirotope by Lemma~\ref{all:dualchi}. Exact support gives
pairwise nonproportional covectors, and their spanning was proved above.

Every added row is zero-free by equality in \eqref{all:count}.
Its transformed target $x_i=u_iT$ has strict signs
$\sgn(c_j)\sgn(M_{ij})$ against $\ell_j$. Lemma~\ref{all:strict}
gives a rational $x'_i$ with those signs against the single fixed
rational configuration $\ell'_j$, for every added row. Multiply
rational column $j$ by $\sgn(c_j)$, multiply rational core row $i$
by $\sgn(d_i)$, and leave added rows as chosen. These operations
restore the original reduced pattern. Only the scalar signs are used;
no irrational magnitudes or inverse projectivity are applied to the
rational answer. Undo the relabelling.

In every branch the rational product has rank at most three. Restore
all recorded signed copies and zero rows and columns, without increasing
rank. Since a rational matrix is real, $\mr_\R(A)=3$ supplies the
lower bound. Thus $\mr_\Q(A)=3$.
\end{proof}

The extension uses neither analytic rational density for X nor a
separate rational core for each new row. Rational density is used only
in the open cones of row vectors for one already fixed rational core.
No conclusion for an infinite matrix follows from the finite simultaneous
sign-preservation argument.

\section{Why eleven columns are enough}\label{col:eleven}

Elkies' ten-point construction, as presented by Solymosi
\cite[Section 4 and Appendix 6]{solymosi}, gives a sharp upper bound
complementary to Candidate theorem~\ref{all:c10}.  The irrational
geometry is prior work.  We supply the exact selected-pattern bridge,
including points at infinity and the precise imported arithmetic.

The eleven selected triples, in order, are
\begin{equation}\label{col:11triples}
 15\,10,\ 358,\ 457,\ 259,\ 137,\ 48\,10,\
 128,\ 39\,10,\ 146,\ 236,\ 679.
\end{equation}
In the source a construction-step reference to the pair $(9,4)$
conflicts with its final list and subsequent algebra, which use $(9,7)$.
We use the displayed final list \eqref{col:11triples}; all deductions
here are from that list itself.

Write $d=\sqrt2$.  A real point realization is
\begin{equation}\label{col:11points}
\begin{array}{c|c@{\qquad}c|c}
1&(-1,-1,1)&2&(3+2d,1+d,1)\\
3&(-1,0,1)&4&(1,1,1)\\
5&(1,0,0)&6&(1+2d,1+2d,7)\\
7&(-1,1,1)&8&(1,0,1)\\
9&(-3-2d,1+d,1)&10&(1,-1,1).
\end{array}
\end{equation}
For each triple in \eqref{col:11triples}, take the cross product of
its first two point representatives as covector, and let $A_{11}$ be
the sign matrix of all ten-by-eleven evaluations.  Thus the signs as
well as the zeros are specified without an orientation choice left open.
With the column order \eqref{col:11triples}, the resulting pattern is
\begin{equation}\label{col:11matrix}
 A_{11}=\begin{pmatrix}
 0&-&-&-&0&-&0&+&0&+&+\\
 +&+&+&0&-&+&0&-&-&0&-\\
 +&0&-&-&0&-&+&0&+&0&+\\
 +&+&0&-&-&0&+&-&0&-&-\\
 0&0&0&0&-&+&-&-&-&+&-\\
 +&+&-&-&-&-&+&-&0&0&0\\
 +&+&0&-&0&-&+&-&+&-&0\\
 +&0&-&-&-&0&0&-&-&+&+\\
 +&+&+&0&+&-&+&0&+&-&0\\
 0&-&-&-&-&0&-&0&-&+&+
 \end{pmatrix}.
\end{equation}
Direct calculation in $\Q(d)$ gives exactly these signs and the
indicated zero set for every selected line.  It can be checked with the exact
rule $d^2=2$, comparing a nonzero $u+vd$ by the signs of $u,v$ and,
when those differ, $u^2-2v^2$.  The supporting exact certificate includes
all eleven zero sets.  The point/line factorization gives real rank at
most three.  Rows $(1,2,6)$ and columns $(128,146,236)$ have mask
\[
 \begin{pmatrix}0&0&*\\0&*&0\\ *&0&0\end{pmatrix},
\]
where every star is nonzero.  Its determinant has one nonzero term, so
every matrix with this sign pattern has rank at least three over any
field.  Consequently $\mr_\R(A_{11})=3$.

We now exclude rational rank three using only the selected zero pattern.
Its ten row zero-supports are distinct, and no row or column is zero.
A rank-three factorization therefore gives ten distinct projective
points and eleven distinct lines with exactly the selected supports.
Each point has at least three selected incidences.  A line containing
$s\geq4$ points would require at least $3s\geq12$ selected lines,
as in Section~\ref{col:cores}, and is impossible.  In particular
$1,4,7,10$ form a projective frame: each corner triple contains either
pair $1,7$ on $137$ or pair $4,10$ on $48\,10$, so a dependent triple
would already violate selected support.  Over $\Q$ a rational
projectivity normalizes them to the four corners
\[
 1=(-1,-1,1),\quad4=(1,1,1),\quad
 7=(-1,1,1),\quad10=(1,-1,1).
\]
Lines $15\,10$ and $457$ force $5=(1,0,0)$.  The opposite vertical
side lines $137$ and $48\,10$, together with $358$, give
$3=(-1,a,1)$ and $8=(1,a,1)$.  Their common height is finite: the
point at vertical infinity would make $3=8$.  Distinctness excludes
$a=1,-1$.

Retain the possibly infinite common horizontal height of $2,9$ as
$[B:T]\in\mathbb P^1$.  Lines $128$, $39\,10$, and $259$ give
\begin{equation}\label{col:29}
\begin{aligned}
 p_2&=(2B+(1-a)T,(a+1)B,(a+1)T),\\
 p_9&=(-2B-(1-a)T,(a+1)B,(a+1)T).
\end{aligned}
\end{equation}
The case $T=0$ is included; the selected line $259$ may be the line at
infinity.  Point $6$ lies on $146$, so write $p_6=(u,u,v)$.
The other two incidences $236$ and $679$ give homogeneous linear
equations in $(u,v)$.  Their coefficient determinant is twice
\begin{equation}\label{col:Q}
 Q=(a^2+6a+1)B^2-2(3a^2+1)BT+(2a^3-a^2-1)T^2.
\end{equation}
For example the equations, up to separate nonzero factors, are
$-D_1u+N_1v=-D_2u+N_2v=0$, where
\[
\begin{array}{ll}
D_1=(1-a)B+(a^2+a+2)T,&N_1=(3a+1)B+(-a^2+a)T,\\
D_2=(a+3)B-(3a+1)T,&N_2=-(a-1)(B+T).
\end{array}
\]
Since $(u,v)\ne(0,0)$, we obtain $Q=0$ without dividing by any
coordinate of point $6$.  This handles its infinity cases as well.
If $T=0$, it forces $a^2+6a+1=0$, which has no rational root.
Thus a rational realization must have $T\ne0$; put $b=B/T$.

For rational $a,b$ satisfying $Q(a,b,1)=0$, put
\begin{equation}\label{col:arithmetic}
 A_0=a^2+6a+1,\quad C_0=3a^2+1,\qquad
 x=-a,\qquad y=\frac{A_0b-C_0}{2(a+1)}.
\end{equation}
The denominators are nonzero: $a\ne-1$, and $A_0$ has no rational
root.  Completing the square in $Q$ gives
\[
 2y^2=x^3+x^2-x+1.
\]
The affine change $x=2w-1$, $y=2z+1$ identifies this curve over
$\Q$ with
\[
 E:\quad z^2+z=w^3-w^2.
\]
Here the required imported arithmetic is exactly the complete rational
point group: $E$ has rank zero and torsion group $\mathbb Z/5\mathbb Z$,
with finite points $(0,0),(0,-1),(1,0),(1,-1)$ and the point at infinity
\cite{lmfdb11a3}. Solymosi \cite[Appendix 6]{solymosi} gives the
geometric reduction and finite-point conclusion, referring to this record.
Rank/descent has not
been independently replayed for this paper.  The listed finite points
have $x=\pm1$, hence $a=\pm1$, already excluded by corner collisions.
An affine point from \eqref{col:arithmetic} cannot be the point at
infinity.  This proves rational rank-three impossibility.

\begin{candidate}\label{col:sharp11}\label{col:upper}\label{all:sharp11}
Among finite sign patterns with at most three zeros in each entire
column and with arbitrary finite row count, eleven is the least number of columns for which
$\mr_\R=3<\mr_\Q$ can occur.
\end{candidate}

\begin{proof}
Candidate theorem~\ref{all:c10} excludes at most ten columns for every finite row count.
The explicit ten-by-eleven pattern $A_{11}$ has real minimum rank three
and rational minimum rank at least four by the preceding argument.
\end{proof}

This is a column threshold in the stated three-zero class, with no finite row bound. It asserts
neither minimum area nor priority for an irrational configuration.  It
uses the prior Elkies--Solymosi obstruction, with an explicit selected
support and infinity-case bridge.

\section{The ten-row cubic example and its provenance}

Fang et al.\ \cite[Conjectures 5.1 and 5.2]{fang} asked whether real
minimum rank three and at most three zeros per column force rational minimum
rank three, first for sign patterns and then for zero--nonzero patterns.
The sign conjecture already appears in Jing et al.'s 2013
preprint~\cite[Conjecture 5.1]{jing}. The published article retains both
statements without a bound on the number of zeros per row.
The motivation preceding them invokes the lack of known nonrational
point--line configurations with at most three selected points per line.
The June 2013 arrangement below already supplies such geometry.

The same dual arrangement is tabulated by Amram, Cohen, Teicher and
Ye~\cite[Tables 17--18, case 12.B.3.b.ii]{amram}, whose arXiv v1 record is
dated 25 June 2013, before the December 2013 conjecture. Table 18 gives
$h(s)=s^3+s^2-s+1$; with $f(t)=t^3-t^2+t+1$, the identity
$h(s)=s^3f(1/s)$ identifies the reciprocal cubic. An explicit relabeling of
all twelve incidences is retained in the support's attribution record.
Isham et al.\ \cite[Example 3.7]{isham} give the ten-point labeling and
polynomial used here. Both sources are credited; neither the arrangement
nor its cubic obstruction is a discovery of this note.

Isham et al.'s distinction between an auxiliary scheme and a strong
realization space \cite[Remark 2.16]{isham} also matters: auxiliary coordinates
alone do not verify the required signs and nonincidences. Here we give those
data and derive rational exclusion directly from the selected support.
The point--line dictionary and earlier arrangement tables already give a
short route to the obstruction. The proposed reader value is the explicit
signed matrix, elementary proof and small integer rank-four witness.
No first explicit matrix priority is claimed.

The TenArcs project, later titled the Superfiguration Zoo, also records
this configuration and the equivalent cubic $x^3-4x^2+6x-2=f(x-1)$.
The configuration is present in October 2015 and the cubic by 16 May
2016~\cite{zoo}. The project is the work of Kaplan, Kimport, Lawrence,
Peilen and Weinreich; its paper credits the website to Lawrence and
Weinreich~\cite[reference 11]{kaplan}. The pinned data and complete
twelve-incidence relabeling are recorded in the support. Repository dates
are source-history evidence, not independent proof of public deployment.

Shitov~\cite{shitov} gave negative answers to the higher-rank
Problems 5.3 and 5.5 of~\cite{fang}. His block construction increases the
rank and does not address the fixed-rank-three assertions considered here.

Wei Gao's dissertation~\cite[Section 4.5, p.~90]{gao} states the sign
version as Conjecture 4.5.1 and the zero--nonzero version separately as
Conjecture 4.5.2. Both have the at-most-three-zeros-per-column hypothesis;
neither imposes a three-zero bound on rows. The support-only argument below
answers both exact statements.

Index rows by $1,\ldots,10$. Index columns, in this fixed order, by
\begin{equation}\label{eq:lines}
 123,\ 145,\ 167,\ 189,\ 24\,10,\ 257,\ 268,\ 347,\ 358,\ 469,\ 56\,10,\ 79\,10.
\end{equation}
A label denotes a set of three row indices; for example $24\,10$ means
$\{2,4,10\}$. Define $A=\sgn(B)$, where
\begin{equation}\label{eq:B}
\setlength{\arraycolsep}{3.5pt}
B=\begin{pmatrix}
0&0&0&0&-1&1&2&-1&1&-2&2&-2\\
0&-1&-1&-2&0&0&0&-1&1&-3&1&-1\\
0&1&1&2&-1&1&2&0&0&1&1&-1\\
1&0&1&1&0&1&3&0&1&0&2&-1\\
1&0&1&1&1&0&1&1&0&2&0&1\\
2&-2&0&-2&3&-1&0&1&1&0&0&2\\
1&-1&0&-1&1&0&1&0&1&-1&1&0\\
2&-1&1&0&3&-1&0&2&0&3&-1&3\\
4&-2&2&0&3&1&6&1&3&0&4&0\\
-1&-1&-1&-1&0&-1&-1&-1&1&-1&0&0
\end{pmatrix}.
\end{equation}
The zero rows in each column are exactly its label in \eqref{eq:lines}.

\begin{candidate}\label{thm:main}
For the sign pattern $A=\sgn(B)$ in \eqref{eq:B}, every column has exactly
three zeros, and
\[
 \mr_\R(A)=3,\qquad \mr_\Q(A)=4.
\]
Consequently \cite[Conjecture 5.1]{fang},
\cite[Conjecture 5.1]{jing} as stated in arXiv:1312.6162v1, and
\cite[Conjecture 4.5.1]{gao} have negative answers.
\end{candidate}

Forgetting signs gives the same minimum-rank gap for the zero--nonzero
support: the real witness, rational support obstruction and integer
rank-four witness below apply unchanged. Thus the separately stated
zero--nonzero assertions \cite[Conjecture 5.2]{fang} and \cite[Conjecture 4.5.2]{gao} also have proposed
negative answers.

\paragraph{Strategy.}
A rank-three factorization turns rows into projective points and columns
into line covectors. Explicit real factors provide the required signs.
The crux is the converse over $\Q$: the zero and nonzero entries force a
nondegenerate rational coordinate frame, then a cubic with no rational root.
This part concerns only support and does not need sign-preserving coordinate
changes. Finally the integer matrix $B$ has rank four. A support minor excludes
rank below three throughout.

\section{The real certificate and the lower bound}

Let $a$ be the real root of $f(t)=t^3-t^2+t+1$, and set
\[
 b=1+a-a^2,\qquad c=1-a^2.
\]
The derivative satisfies $f'(t)=3(t-1/3)^2+2/3>0$. Since
\[
 f(-11/20)=-151/8000<0,\qquad f(-1/2)=1/8>0,
\]
the root exists, is unique, and obeys
\begin{equation}\label{eq:bounds}
 -11/20<a<-1/2,\qquad a+1>0,\quad c>0,\quad b=-a^3>0.
\end{equation}
These are rigorous rational bounds, not decimal approximations.

Take the following point vectors as the rows of a $10\times3$ matrix $U$:
\begin{equation}\label{eq:points}
\begin{aligned}
p_1&=(0,1,1),&p_2&=(0,0,1),&p_3&=(0,1,0),\\
p_4&=(1,1,1),&p_5&=(1,0,0),&p_6&=(1,a,a+1),\\
p_7&=(1,0,1),&p_8&=(1,a,0),&p_9&=(1,b,c),\\
p_{10}&=(a,a,a+1).&&&&
\end{aligned}
\end{equation}
The columns of the $3\times12$ matrix $V$ are the line covectors in
Table~\ref{tab:covectors}, in order \eqref{eq:lines}. The entry of $UV$ in
row $i$ and column $\lambda$ is $\ell_\lambda(p_i)$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
$\lambda$&$\ell_\lambda$&$\lambda$&$\ell_\lambda$\\
\midrule
$123$&$(1,0,0)$&$268$&$(-a,1,0)$\\
$145$&$(0,1,-1)$&$347$&$(1,0,-1)$\\
$167$&$(1,1,-1)$&$358$&$(0,0,1)$\\
$189$&$(-a,1,-1)$&$469$&$(1,-a,a-1)$\\
$24\,10$&$(1,-1,0)$&$56\,10$&$(0,a+1,-a)$\\
$257$&$(0,1,0)$&$79\,10$&$(-a,-1,a)$\\
\bottomrule
\end{tabular}
\caption{Oriented covectors for the real factorization. The listed
orientations define the signs; arbitrary reversals would change columns of $A$.}
\label{tab:covectors}
\end{table}

Appendix~\ref{app:products} gives every one of the 120 products. Its signs
follow from \eqref{eq:bounds} and agree entrywise with $\sgn(B)$.
For example, the entries on $p_9$ require the identities $b-c=a$ and
\[
 1-ab+(a-1)c=1-a^2-c=0,\qquad
 (a+1)b-ac=b+a(b-c)=1+a>0.
\]
On the last selected line,
\[
 \ell_{79\,10}(p_9)=-a-b+ac=-f(a)=0,
 \qquad \ell_{79\,10}(p_{10})=0
\]
with the latter equality holding identically in $a$.
Thus the cubic is used at $p_9$, not at $p_{10}$.
All other displayed nonzero products have their asserted strict signs from
\eqref{eq:bounds}; the table leaves no selected nonincidence implicit.
It follows that $\mr_\R(A)\leq3$.

For any matrix $M$ with this zero and nonzero support, the submatrix on rows
$2,3,5$ and columns $1,2,6$ has the form
\begin{equation}\label{eq:support-minor}
 \begin{pmatrix}0&u&0\\0&v&w\\z&0&0\end{pmatrix},
 \qquad uwz\ne0.
\end{equation}
Its determinant is $uwz$, so $\rank M\geq3$ over either field. In particular,
the real upper bound is attained.

\section{The rational obstruction: the coordinate frame is forced}\label{sec:cubic-obstruction}

We show that even the selected zero and nonzero support has no rational
rank-three realization. This supplies the infinite arithmetic obstruction;
no denominator bound or enumeration of rational coordinates is used.

Suppose that $M\in\Q^{10\times12}$ has that support and rank three.
Choose three independent columns of $M$ as a rational matrix $X$.
Every column has rational coefficients in this basis, giving a rational
factorization $M=XY$, with $X$ of size $10\times3$ and $Y$ of size
$3\times12$. Every row and column of $M$ has a nonzero entry, so its row
vectors $p_i$ in $X$ and column covectors $\ell_\lambda$ in $Y$ are nonzero.
They define projective points and projective lines over $\Q$.

The ten row zero sets are pairwise different, and the twelve column zero
sets are pairwise different, as read from \eqref{eq:B}. Proportional row
vectors would have identical zero sets against all the covectors; proportional
covectors would likewise have identical zero sets. Hence the projective
points are pairwise distinct, as are the selected lines.

\paragraph{The nondegenerate frame.}
The points $p_2,p_3$ are distinct on $\ell_{123}$, whereas $p_5$ is outside
that line. Their vectors therefore form a rational basis in the order
$p_5,p_3,p_2$. In this basis $p_1$ lies in the span of the last two vectors.
Both of its coefficients are nonzero because $p_1$ differs from $p_2$ and
$p_3$. Rescaling these two basis vectors gives
$p_1=(0,1,1)$ while retaining representatives
$p_2=(0,0,1)$, $p_3=(0,1,0)$ and $p_5=(1,0,0)$.
The line $\ell_{145}$ is the span of $p_1$ and $p_5$. Write its point $p_4$
as $\alpha p_5+\beta p_1$. Here $\alpha\ne0$ because $p_4$ is outside
$\ell_{123}$, and $\beta\ne0$ because $p_4\ne p_5$. Normalize the point
by $\beta$ and replace the first basis vector by $(\alpha/\beta)p_5$;
then $p_4/\beta$ has coordinates $(1,1,1)$.
We have obtained, entirely over $\Q$,
\begin{equation}\label{eq:frame}
 p_1=(0,1,1),\quad p_2=(0,0,1),\quad p_3=(0,1,0),\quad
 p_4=(1,1,1),\quad p_5=(1,0,0).
\end{equation}
The first selected line now has equation $x=0$.
Points $p_6,\ldots,p_{10}$ are outside it, so each can be represented
rationally with first coordinate one.

These operations preserve zero and nonzero products but may reverse signs
of individual point representatives or covectors. That is sufficient: the
contradiction assumes only the support of $M$. We make no sign-preserving
projective-normalization claim.

\paragraph{Forcing the coordinates.}
Distinct pairs determine their selected lines. From \eqref{eq:frame},
$\ell_{257}$ has equation $y=0$ and $\ell_{347}$ has equation $x-z=0$.
Thus $p_7=(1,0,1)$. The line $\ell_{358}$ has equation $z=0$, so write
$p_8=(1,t,0)$ with $t\in\Q$. Distinctness of $p_8$ and $p_5$ gives
$t\ne0$.

The line through $p_2$ and $p_8$, namely $\ell_{268}$, has equation
$-tx+y=0$. The line through $p_1$ and $p_7$, namely $\ell_{167}$,
has equation $x+y-z=0$. Their incidence with $p_6$ forces
\[
 p_6=(1,t,t+1).
\]
The selected line $\ell_{189}$ through $p_1$ and $p_8$ has equation $-tx+y-z=0$;
the line through $p_4$ and $p_6$ has equation
$x-ty+(t-1)z=0$. The latter covector is nonzero for every $t$,
and the distinctness already proved makes it the selected line $\ell_{469}$.
Substitution of $p_9=(1,y,z)$ in these two equations gives
\[
 y-z=t,\qquad 1-ty+(t-1)z=0.
\]
Eliminating $y$ gives $z=1-t^2$ and $y=1+t-t^2$, with no division by
a parameter. Consequently
\[
 p_9=(1,1+t-t^2,1-t^2).
\]

The line $\ell_{24\,10}$ has equation $x-y=0$, and the line through
$p_5,p_6$, namely $\ell_{56\,10}$, has equation
$(t+1)y-tz=0$. Since $t\ne0$, their incidence with $p_{10}$ yields
\[
 p_{10}=(1,1,(t+1)/t).
\]
Finally the covector $(-t,-1,t)$ vanishes at $p_7$ and $p_{10}$ and is
nonzero. These points are distinct, so it represents $\ell_{79\,10}$.
Its value at $p_9$ must vanish:
\begin{equation}\label{eq:forced}
 -t-(1+t-t^2)+t(1-t^2)=-(t^3-t^2+t+1)=0.
\end{equation}
The rational-root theorem for this monic integer cubic leaves only
$t=1$ or $t=-1$, but $f(1)=2$ and $f(-1)=-2$.
This contradicts $t\in\Q$. Together with \eqref{eq:support-minor},
this excludes every rational matrix of rank at most three having the support,
and hence excludes every such matrix with sign pattern $A$.

\section{An integer rank-four witness}\label{sec:integer}

The existence of a rational rank-four realization already follows from
Jing et al.'s preprint~\cite[Theorem 3.4]{jing}: its hypotheses hold with
$r=k=3$ and maximum rank $10$. A nonzero matching uses columns
$5,2,4,3,1,8,9,10,11,6$ for rows $1,\ldots,10$.
For the zero--nonzero support, the published
\cite[Theorem 3.3]{fang} also gives this upper bound directly.
The following integer witness is an explicit certificate of the known
upper bound. For completeness it can be checked without computing
the rank of a large symbolic matrix. Let $P$ have the following nine rows:
\[
\begin{gathered}
(0,1,1),\ (0,0,1),\ (0,1,0),\ (1,1,1),\ (1,0,0),\\
(2,-1,1),\ (1,0,1),\ (2,-1,0),\ (4,1,3).
\end{gathered}
\]
Let $Q$ have the following twelve columns, in order \eqref{eq:lines}:
\[
\begin{gathered}
(1,0,0),\ (0,1,-1),\ (1,1,-1),\ (1,2,-2),\\
(1,-1,0),\ (0,1,0),\ (1,2,0),\ (1,0,-1),\\
(0,0,1),\ (2,1,-3),\ (0,1,1),\ (1,-1,-1).
\end{gathered}
\]
Direct multiplication gives the first nine rows of $B$ as $PQ$. If $r$ is
the last row of $B$, then the full integer factorization is
\begin{equation}\label{eq:integerfactor}
 B=\begin{pmatrix}P&0_{9\times1}\\0_{1\times3}&1\end{pmatrix}
   \begin{pmatrix}Q\\r\end{pmatrix}.
\end{equation}
The block on the left has size $10\times4$, so $\rank B\leq4$.
On rows $1,2,5,10$ and columns $1,2,6,3$, in precisely those orders,
the minor is
\[
\begin{pmatrix}
0&0&1&0\\0&-1&0&-1\\1&0&0&1\\-1&-1&-1&-1
\end{pmatrix}.
\]
Expanding in its first row gives
\[
\det\begin{pmatrix}0&-1&-1\\1&0&1\\-1&-1&-1\end{pmatrix}=1.
\]
Thus $\rank B=4$. Since $A=\sgn(B)$, this proves the rational upper
bound four and completes the written argument for
Candidate theorem~\ref{thm:main}.

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The nine-row conclusion allows any finite column count. Candidate
theorem~\ref{all:c10} permits any finite row count, at most ten columns,
and at most three zeros in each entire column. Together with the prior
configurations these give the candidate sharp row threshold ten and the
global column threshold eleven within that three-zero class. The
unrestricted nine-column gaps in \cite[Theorem 2.9]{arav} lie outside
this sparse conclusion; an eleven-column minimum without the zero bound
is not claimed. The proofs use published classifications; no new matroid
classification is claimed. Extra unselected collinearities are allowed.
For X we prove finite sign occupancy and complete dual orientation control,
not full analytic rational density. No minimum-area or infinite-row
claim follows. The cubic
$10\times12$ example has rational rank four by its displayed integer witness;
the eleven-column sharpness deduction needs only rational rank greater than
three and does not assert a new rank-four witness for that pattern.

\paragraph{Research standard, status and verification.}
This work follows the author's own published \emph{AI Assisted Mathematical
Research Public Release Standard (AIM-R)}, normative version 2.6,
editorial edition 2 \cite{aimr}, together with its organization and
readability companion \cite{guide}. These identify a research and
verification protocol, not external accreditation. The matching
\texttt{PUBLIC\_RESEARCH\_ASSURANCE\_RECORD.md} and
\texttt{VERIFICATION\_REPORT.md} in the Version 5 support record map the
claims to their premises and verification coverage.

The arbitrary-row proof depends on the original-zero dichotomy, local
reconstruction, complete X dual orientation, strict-cone lemma and gauge
restoration in Section~\ref{all:section}, together with the retained
ten-row weak-coordinate and finite-sign arguments of
Sections~\ref{col:section}--\ref{col:coverage}.
The dual-orientation bridge has retained exact checks of thirty pair identities,
hundred point--line products and all 120 dual determinants, with ten zeros
and rejected incorrect variants. The separate rational check covers the
37 occupants, their 1110 pairs, 3700 products and 4440 determinants.
These checks do not verify the original-zero reduction or strict-cone
argument by themselves.
The 37-class result has exact root isolation, coverage and independent rational
witness checks; those finite predicates do not by themselves prove the
universal reduction or source bridges. The finite classifications, Sink's
strong-realization rational-density theorem and its arithmetic, and the
rank-zero elliptic-curve arithmetic for sharpness remain imported; they were
not independently replayed. Section~\ref{col:sink} replaces the earlier
weak-moduli characteristic-zero smoothness premise for V, VIII and IX with
explicit full-domain charts and written arguments. Its rational polynomial
identities, primitive quadratics and 330 modular nondivisibility witnesses
have exact finite checks. These checks support the chart algebra; they do
not verify the local analytic, Galois or quotient arguments by themselves.
The standard-library modular program regenerates and checks its witnesses;
it is not a general external-JSON certificate reader. The accompanying report
gives the precise trust base, shared helper exposure and the distinction
between newly run and carried checks.

The nine-row proof depends on the cited finite classification and its
reported coordinate reductions over $\Q$, the written global-coordinate
and rational-density bridge of Section~\ref{sec:charts}, the Perles
normalization and deformation of Section~\ref{sec:perles}, and the
stable-kernel/sign argument of Sections~\ref{sec:kernels} and
\ref{sec:nineproof}. Internal source inspection and rederivation support
that bridge; they do not independently replay the classification.
The retained exact Perles check covers eight raw incidence identities,
all 84 point triples, all 36 point pairs, 144 selected-line product signs
and three rejected incorrect formulas. These finite checks do not verify
the universal coordinate or sign arguments by themselves.

For the cubic example, real minimum rank three is supported by the real
factors, all 120 products and signs, and the support minor. Rational
exclusion is the written factorization, normalization and forced-cubic
argument of Section~\ref{sec:cubic-obstruction}; rank-four attainment is
the integer factorization and determinant-one minor of
Section~\ref{sec:integer}. The consequences for the named 2013, 2016 and
2018 conjectures depend on these parts and their exact cited statements.
All principal claims remain candidates and none is formalized. Complete
independent verification of the load-bearing general arguments remains
the completion action for established status; finite replay does not
supply that coverage.

Two participating implementations checked the real certificate with exact
algebraic arithmetic and rational sign bounds; agreement was checked after
the recorded column orientations were aligned. The baseline also tested
all 120 point triples, a diagnostic stronger than needed by the proof.
The second implementation checked all 120 integer factor products, the
rank-four minor, 36 pre-quotient polynomial incidence identities and five
deliberately incorrect variants, which were rejected. The report records
the implementations' actual independence and exposure limits. These are
internal mechanical and AI checks, not outside review or a formal proof of
the normalization argument.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex supplied substantive derivation, source assessment, proof
criticism, checker development and exposition. Robert Barritz directed
the scope and preparation and retains sole authorship and correction
responsibility; no human mathematical examination has occurred.
ChatGPT (OpenAI) and Claude Opus 5.5 (Anthropic) supplied adversarial AI
review of the earlier row, ten-row column and arbitrary-row arguments,
including the dual-orientation bridge and sparse eleven-column deduction,
conditional on their inherited premises. Claude's earlier Revision 8 review
also proposed the chart-and-smoothness route now developed for V, VIII and IX.
Participating Codex work supplied the present proof development, certificate
checks, source assessment and exposition. Claude Opus 5.5 subsequently
provided substantive adversarial AI review of the assembled characteristic-zero
bridge in Revision 12, with independently written finite checkers. That review
covers Section~\ref{col:sink}; other branches retain their earlier review scope.
The reviewer used the same model family as the route's proposer and saw the
existing exposition assessment. It is not independent human examination or
verification of Sink's density arithmetic. The present editorial corrections
are carried through an affected-difference check. The supporting report records
exact editions, exposure, dispositions and separate exposition assessments.
None of these AI assessments is human mathematical examination.

\paragraph{Tool and Computational Resource Disclosure.}
The finite certificate checks use Python and SymPy for exact polynomial and
algebraic arithmetic, and an independent standard-library rational checker, with
rational interval bounds to determine real signs, and exact integer
matrix arithmetic. The report distinguishes the baseline's algebraic
implementation from the independent standard-library rational checker.
The imported classification uses Julia/OSCAR computer algebra. The root
replay checks the fixed finite certificates; no new classification,
imported moduli/Mordell--Weil computation or rational-occupant discovery
search is made for this revision. The dual-orientation evidence is carried
from its completed symbolic and separate rational checks. The present
characteristic-zero chart certificates were checked by exact symbolic and
standard-library rational or modular arithmetic; the certificate-producing
Gr\"obner-basis discovery is not rerun by those checkers. There is no
theorem-prover formalization. Reproducing the supplied finite certificates
requires the supplied source and its documented software dependencies,
but no external AI service, solver search, accelerator or network access
to check the mathematical data. Host details, actual execution receipts
and resource scope are in the report; AI-service inference resources were
not measured.

\paragraph{Reproducibility and supporting material.}
The companion archive is
\nolinkurl{RANK3_THREE_ZERO_COUNTEREXAMPLE_V5_SUPPORT.zip}.
Its \texttt{README.md} gives the entry points, and its versioned
\texttt{VERIFICATION\_REPORT.md} identifies this article by title and
Version 5, dated 6 November 2026. The reading PDF is
\nolinkurl{RANK3_THREE_ZERO_COUNTEREXAMPLE_V5.pdf}.
The archive contains the exact definitions, source,
certificates, evidence and claim-to-premise map needed for independent
inspection. The report records actual file identities and commands.
Reading the proof is the mathematical inspection route; checking hashes
tests identity; quick diagnostics check selected interfaces; the declared
full finite replay checks the supplied certificate predicates, not the
imported classification. None of these operations replaces examination
of the general proofs. These filenames identify the
article and its accompanying support set.

Published Version 4 extends the ten-column theorem to every finite row count and gives
the corresponding global eleven-column minimum within the three-zero class.
It includes the explicit exposition, notation and gauge clarifications of
the reviewed argument and is at
\url{https://doi.org/10.5281/zenodo.24019376}. Version 5
adds the characteristic-zero weak-boundary bridge without changing those
threshold statements. Published Versions 1, 2 and 3 retain their own exact
article and support identities. Version 2, containing the nine-row proof, is
at \url{https://doi.org/10.5281/zenodo.23964308}. Version 3 added the ten-row,
ten-column theorem, its finite sign-occupancy proof and the selected-support
eleven-column sharpness bridge; it is at
\url{https://doi.org/10.5281/zenodo.23990606}. The version family is
\url{https://doi.org/10.5281/zenodo.23956467}.

Source and overlap checks for the column theorem and the Elkies--Solymosi
bridge were performed on 5 November 2026, with the arbitrary-row proof's
targeted attribution and overlap check on 6 November 2026; the valid earlier cubic and
nine-row source inspections are carried at their stated scope. The 2018
article was previously read in full HTML, confirming its Conjectures 5.1
and 5.2. Both \url{https://aixiv.online/} and
\url{https://aixiv.science/} were explicitly searched at the applicable
checkpoints, most recently on 6 November 2026, with partial native/index/list
coverage and retry actions recorded in the support. The full Sturmfels source remained inaccessible;
its abstract does not rule out every possible oriented-classification overlap.
Solymosi's arXiv v2 is the inspected source for the appendix, not an assumed
identical final journal body. No full-corpus negative search or current-priority
clearance is claimed. Source/version precision and retry actions remain in
the report. The unread 1991 body remains an exact-overlap limit. The adjacent ten-point work
\cite[Question 4.3(2)]{isham} asks a broader rational-density question;
the present finite signed result does not resolve that question or establish
absence of ongoing work in the area.

\paragraph{Reuse and declarations.}
Original text and code are offered under CC0 1.0 Universal, as specified
in the companion \texttt{LICENSE.md}. Cited works and
imported third-party material retain their applicable rights. No
third-party configuration or source paper is relabelled as original work.

\paragraph{Corrections.}
Reports may be submitted through
\url{https://tally.so/r/XxVr7O}; identify the statement and this edition.
Credible material reports are to be acknowledged within seven calendar
days, with an interim status within thirty calendar days if unresolved.
Earlier editions will be preserved and substantive corrections linked to
the affected edition. The author retains responsibility for investigating
and acting on mathematical and exposition defects.

\appendix
\section{All real point--line products}\label{app:products}

The tables list $\ell_\lambda(p_i)$ for \eqref{eq:points} and
Table~\ref{tab:covectors}. They use $b=1+a-a^2$, $c=1-a^2$ and $f(a)=0$.
Every displayed nonzero quantity has a strict sign from \eqref{eq:bounds}.
In particular $a<0$, $a-1<0$, $a-a^2<0$, $a^2-a>0$ and
$a(a+1)<0$. Reading each column label as its zero triple verifies exactly
three zeros per selected line, and comparing signs with \eqref{eq:B}
verifies the entire sign pattern. The only nonidentical vanishing product
that requires the cubic is $\ell_{79\,10}(p_9)=-f(a)$.

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$\lambda$&$p_1$&$p_2$&$p_3$&$p_4$&$p_5$\\
\midrule
$123$&$0$&$0$&$0$&$1$&$1$\\
$145$&$0$&$-1$&$1$&$0$&$0$\\
$167$&$0$&$-1$&$1$&$1$&$1$\\
$189$&$0$&$-1$&$1$&$-a$&$-a$\\
$24\,10$&$-1$&$0$&$-1$&$0$&$1$\\
$257$&$1$&$0$&$1$&$1$&$0$\\
$268$&$1$&$0$&$1$&$1-a$&$-a$\\
$347$&$-1$&$-1$&$0$&$0$&$1$\\
$358$&$1$&$1$&$0$&$1$&$0$\\
$469$&$-1$&$a-1$&$-a$&$0$&$1$\\
$56\,10$&$1$&$-a$&$a+1$&$1$&$0$\\
$79\,10$&$a-1$&$a$&$-1$&$-1$&$-a$\\
\bottomrule
\end{tabular}
\caption{Products at the first five points.}
\end{table}

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$\lambda$&$p_6$&$p_7$&$p_8$&$p_9$&$p_{10}$\\
\midrule
$123$&$1$&$1$&$1$&$1$&$a$\\
$145$&$-1$&$-1$&$a$&$a$&$-1$\\
$167$&$0$&$0$&$a+1$&$a+1$&$a-1$\\
$189$&$-a-1$&$-a-1$&$0$&$0$&$-a^2-1$\\
$24\,10$&$1-a$&$1$&$1-a$&$a^2-a$&$0$\\
$257$&$a$&$0$&$a$&$b$&$a$\\
$268$&$0$&$-a$&$0$&$c$&$a-a^2$\\
$347$&$-a$&$0$&$1$&$a^2$&$-1$\\
$358$&$a+1$&$1$&$0$&$c$&$a+1$\\
$469$&$0$&$a$&$c$&$0$&$a-1$\\
$56\,10$&$0$&$-a$&$a(a+1)$&$a+1$&$0$\\
$79\,10$&$a^2-a$&$0$&$-2a$&$0$&$0$\\
\bottomrule
\end{tabular}
\caption{Products at the remaining five points.}
\end{table}
\clearpage
\section{Exact finite coverage and rational witnesses for X}
\label{col:finiteappendix}

This section gives the mathematical certificate for Lemma~\ref{col:finite}.
Exact arithmetic checks of these finite data
and the general coverage argument have different roles: the data do not
prove coverage by themselves, and the coverage argument does not supply
rational occupants by itself.

\subsection{Projection support and completeness}\label{col:projection}

Only roots of $F$ in $b$ are lifted.  It is sufficient to project its
leading coefficient $A_2$, discriminant $D$, and its resultant with each
factor in \eqref{col:13}.  The full resultant table is
\[
\begin{array}{c|l@{\qquad}c|l}
g&\operatorname{res}_b(F,g)&g&\operatorname{res}_b(F,g)\\\hline
a&a^2&b&a(a-t)(a-2)\\
t&t^2&t-1&(t-1)^2\\
a-1&(a-1)^2&b-1&a(a-1)(a+t-2)\\
a-b&at(t+1)(a-1)^2&L&at(t-1)^2\\
L-1&-(t-1)(a-t)(a+t-2)&K&-at(a-t)\\
K-1&t(a-1)(t-1)(t+1)&r&-t(t-1)(a-1)(a-t)\\
a-t&(a-t)^2&&
\end{array}
\]
These identities follow by substitution for linear $b$ factors and the
degree-two resultant formula; a $b$-independent factor has resultant its
square.  The squarefree support, including $A_2$ and $D$, is exactly
\begin{equation}\label{col:firstproj}
 t,\ t-1,\ t+1,\ a,\ a-1,\ a-2,\ a-t,\ a+t-2,\ D(a,t).
\end{equation}
On a connected base cell where these do not vanish, the two real roots
of $F$, if present, are continuous disjoint sheets.  A required factor
cannot vanish on a sheet because its resultant is nonzero.  Its sign
is therefore constant.  A degree drop of that factor introduces no
exception: any common finite root still makes its fixed-degree resultant
vanish.  Since $A_2\ne0$, no root of $F$ escapes to infinity locally.
Intersections of factor boundaries away from $F=0$ have no role in this
lifting problem.

For the second projection, the six nonvertical polynomials
$D,a,a-1,a-2,a-t,a+t-2$ are monic in $a$.
Their discriminants and pairwise resultants have squarefree $t$ support,
together with the already retained vertical factors, equal to
\begin{equation}\label{col:secondproj}
 t,\ t+1,\ t-1,\ t-2,\ t-3,\ P(t),\qquad
 P(t)=t^3-8t^2+24t-16.
\end{equation}
For a short check of this support,
\[
\begin{array}{ll}
D(0,t)=t^2(t-1)^2,&D(1,t)=(t-1)^2,\\
D(2,t)=t^2(t-3)^2,&D(t,t)=t^2(t-1)^4,\\
D(2-t,t)=t^2(t-1)^2(t-3)^2.
\end{array}
\]
Pairwise resultants of the five linear factors add only $t,t-1,t-2$;
the remaining factors come from the quartic discriminant of $D$.
These polynomial identities and squarefree supports are among the
retained exact symbolic checks, rather than claims inferred from a
floating-point plot.

On an open $t$ interval avoiding \eqref{col:secondproj}, all roots
of the six monic polynomials are simple and distinct across polynomials.
They continue by the implicit function theorem.  On a compact subinterval
monicity and bounded coefficients bound all roots, so none can escape to
infinity.  The number and order of real roots are constant.  The open
bands between their ordered root sections are connected; for instance
rescaling between the two continuous boundary functions identifies a
bounded band with an interval times $(0,1)$, and the unbounded bands are
handled similarly.  Each real $F$-root sheet over a band is connected
and has constant factor signs.  Hence one exact sample in each band,
with both real $b$ roots, covers every generic factor string.
Section~\ref{col:coverage} then covers every point of $U$, including
all excluded projection strata.  The exclusions $a=2$ and $t=-1$ here
are sampling boundaries, not new admissibility assumptions.

\subsection{All base samples and the exact evaluation rule}
\label{col:basesamples}

$P'(t)=3(t-8/3)^2+8/3>0$.  Its unique real root $\alpha$ is isolated by
\[
 94/103<\alpha<115/126,
\]
since $P(94/103)=-8/1092727$ and
$P(115/126)=1819/2000376$.  The six critical real numbers are
$-1,0,\alpha,1,2,3$.  Choose respectively the following rational
samples in their seven complementary intervals:
\[
 -2,\quad-1/2,\quad47/103,\quad241/252,\quad3/2,\quad5/2,\quad4.
\]
For each such $t$, the next table gives all ordered real roots of the
squarefree polynomial
$D(a,t)a(a-1)(a-2)(a-t)(a+t-2)$ by rational isolating intervals.
A singleton is an exact root.  Each non-singleton contains one simple
root and no endpoint root.  Exact Sturm counts verify both this assertion
and absence of further real roots.
\begin{center}\small
\begin{tabular}{@{}cl@{}}
\toprule
$t$&Ordered isolating intervals for $a$\\\midrule
$-2$&$[-2], [0], [1], [2], [4]$\\
$-1/2$&$[-1/2], [0], [1], [2], [5/2]$\\
$47/103$&$[0], [7/128,4/73], [65/153,17/40], [47/103],$\\
&$[1], [159/103], [2]$\\
$241/252$&$[0], [1/138,1/137], [47/176,43/161], [63/67,79/84],$\\
&$[65/68,87/91], [197/206,22/23], [1], [24/23,239/229], [2]$\\
$3/2$&$[-905/306,-139/47], [-7/60,-12/103], [0], [1/2], [1],$\\
&$[107/95,98/87], [97/67,139/96], [3/2], [2]$\\
$5/2$&$[-890/81,-879/80], [-45/77,-52/89], [-1/2], [0], [1],$\\
&$[9/8,611/543], [146/75,183/94], [2], [5/2]$\\
$4$&$[-2367/83,-1597/56], [-336/137,-103/42], [-2], [0], [1],$\\
&$[206/187,65/59], [114/61,157/84], [2], [4]$\\
\bottomrule
\end{tabular}
\end{center}
The deterministic sample between consecutive isolating intervals
$[l_i,u_i]$ and $[l_{i+1},u_{i+1}]$ is
$(u_i+l_{i+1})/2$.  The outside samples are $l_1-1$ and $u_k+1$.
This specifies all sixty rational base samples without a rounding choice.
The seven band counts are $6,6,8,10,10,10,10$.

At each rational $(a,t)$ compute $A_2,B_2,C_2$ by expanding $F$ as
a quadratic in $b$ and put $\delta=B_2^2-4A_2C_2$.
If $\delta<0$ there is no real sheet.  Otherwise $\delta>0$, by
the projection exclusions, and take both
\[
 b=\frac{-B_2+\epsilon\sqrt\delta}{2A_2},\qquad\epsilon=-1,1.
\]
This yields fifty-one real base bands and 102 sheet samples.
Evaluate the thirteen factors exactly in $\Q(\sqrt\delta)$.
For $p+q\sqrt\delta$, equal nonzero signs of $p,q$ give the sign
immediately; with opposite signs compare $p^2$ and $q^2\delta$.
Zero is checked as an equality, not against a tolerance.  Applying this
rule to the completely specified sixty bases and the two branches yields
exactly the thirty-seven sign strings in the next table.  Thus the table
is reproducible by finite rational arithmetic and square comparisons,
with root completeness checked by the displayed Sturm predicate.

\subsection{Thirty-seven rational occupants in compact exact form}
\label{col:rationaltable}

To specify rational witnesses without printing very large fractions, use
the following rational operations.  For a fixed rational $t$ homogenize
$F$ to the cubic
\[
 \mathcal H_t(A,B,C)=(A-C)(A+(t-1)B)(A+tB-tC)
                     -AC(A+(t-1)B-tC).
\]
The seeds, all satisfying $\mathcal H_t=0$, are
\[
 O=(1,1,1),\qquad S=(-t,1,0),\qquad
 A_*=(t/(t-2),(t-4)/(t-2),1).
\]
Only $t\ne2$ appears in the table.  Normalize any nonzero projective
vector by dividing by its first nonzero coordinate.  If $P\ne Q$ are
normalized points on the cubic, define
\[
 C_t(P,Q)=\operatorname{norm}
 \bigl((\nabla\mathcal H_t(Q)\cdot P)P
       -(\nabla\mathcal H_t(P)\cdot Q)Q\bigr).
\]
This is the third intersection on their chord, as follows by expanding
$\mathcal H_t(xP+yQ)$; the pure cubic terms vanish.
For the tangent operation $T_t(P)$ choose the first standard coordinate
vector $e_j$, in order $j=1,2,3$, for which
$d=\nabla\mathcal H_t(P)\times e_j$ is not proportional to $P$,
and put
\[
 T_t(P)=\operatorname{norm}
 \bigl(\mathcal H_t(d)P-(\nabla\mathcal H_t(d)\cdot P)d\bigr).
\]
The tangent condition removes the first-order term in
$\mathcal H_t(P+\lambda d)$, giving this formula for its third
intersection.  In all table entries the displayed normalization and
operations are defined and nonzero.  The two unary chord operations are
$O(P)=C_t(P,O)$ and $S(P)=C_t(P,S)$, and $T(P)=T_t(P)$.
In words the symbols $O,S,A$ alone mean the three seeds $O,S,A_*$.
Parentheses prescribe the exact order, evaluated inside out.

After forming a point $(A,B,C)$ with $C\ne0$, set $a=A/C,b=B/C$.
Two additional operations on such a triple $(a,b,t)$ are
\[
 V_b(a,b,t)=\left(a,\frac{a(a-2)(a-t)}{t(t-1)(a-1)b},t\right),\qquad
 V_t(a,b,t)=\left(a,b,\frac{a(a-2)(a-b)}{b(a-1)(b-1)t}\right).
\]
They are the other-root formulas for the quadratics in $b$ and $t$.
Their denominators are nonzero in the two uses below.  The $t$ column
always gives the \emph{initial} seed parameter; $V_t$ changes it to
$52/55$ in its one table entry.  These recipes specify exact rational
coordinates, rather than a search whose failure could leave a class open.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Thirteen signs in order \eqref{col:13}&Initial $t$&Rational recipe\\\midrule
\texttt{++---+------+}&$-4$&$A$\\
\texttt{-------+-++++}&$-4$&$T(A)$\\
\texttt{-----------+-}&$-4$&$S(A)$\\
\texttt{++--+++--+--+}&$-4$&$T(T(O))$\\
\texttt{-------+++++-}&$-4$&$O(T(T(O)))$\\
\texttt{++----+--++++}&$-4$&$T(O(S(A)))$\\
\texttt{+---+-+++++++}&$-4$&$O(S(O(S(A))))$\\
\texttt{++--++++-++++}&$-4$&$S(O(S(O(S(A)))))$\\
\texttt{-+-------+--+}&$-4$&$O(S(O(S(O(S(A))))))$\\
\texttt{------++-+-++}&$-3/4$&$T(A)$\\
\texttt{++--++---++-+}&$-3/4$&$T(T(O))$\\
\texttt{------++++-+-}&$-3/4$&$T(T(A))$\\
\texttt{++-------+-++}&$-3/4$&$T(T(T(A)))$\\
\texttt{-++--+---+---}&$1/8$&$A$\\
\texttt{+-+---++---+-}&$1/8$&$T(A)$\\
\texttt{+++---++-+--+}&$1/8$&$S(A)$\\
\texttt{+++-++---++-+}&$1/8$&$T(T(O))$\\
\texttt{+-+---+++--++}&$1/8$&$T(T(A))$\\
\texttt{+++----------}&$1/8$&$S(T(A))$\\
\texttt{+-+-+-+++++++}&$1/8$&$T(O(A))$\\
\texttt{--+---++-----}&$1/8$&$O(S(A))$\\
\texttt{+++-++++-++++}&$1/8$&$O(S(T(A)))$\\
\texttt{+++-+-+++++++}&$1/8$&$O(T(T(T(O(A)))))$\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Thirteen signs in order \eqref{col:13}&Initial $t$&Rational recipe\\\midrule
\texttt{-+++-+---++--}&$33/32$&$A$\\
\texttt{++++++-+++++-}&$33/32$&$T(A)$\\
\texttt{+-++--+------}&$33/32$&$T(T(O))$\\
\texttt{++++-+-+-+---}&$33/32$&$T(O(A))$\\
\texttt{+-+++-++----+}&$33/32$&$S(T(T(O)))$\\
\texttt{-+++---+-----}&$33/32$&$T(T(T(A)))$\\
\texttt{+++++-++++-++}&$33/32$&$O(S(T(A)))$\\
\texttt{+-+++-+++----}&$33/32$&$S(T(T(T(A))))$\\
\texttt{++++---+++---}&$17/16$&$T(T(T(O(A))))$\\
\texttt{+-+++-++++-++}&$17/16$&$S(T(T(T(O(A)))))$\\
\texttt{-+++-+-++----}&$4$&$T(T(O))$\\
\texttt{+++++-+++----}&$4$&$S(T(T(O)))$\\
\texttt{++--+-+++++++}&$-4$&$V_b(T(T(T(A))))$\\
\texttt{+++--+-+-++--}&$-4$&$V_t(S(O(S(A))))$\\
\bottomrule
\end{tabular}
\end{center}
For example the first recipe gives $(t,a,b)=(-4,2/3,4/3)$;
the last gives $(52/55,16/21,32/21)$.  Every row is checked by
expanding its rational operations, testing $F=0$, the thirteen stated
strict signs, and all hundred direct products from
\eqref{col:xpoints}--\eqref{col:xlines}.  There are thirty zeros
with exactly the supports \eqref{col:xtriples}, and seventy required
nonzeros.  Thus these are admissible rational occupants of all the
strings produced by the complete real-sheet calculation.

The independently coded retained checker uses rational arithmetic and
Sturm sequences for the root counts, and separate exact matrix products
for the witness test.  Its positive results include all 102 sheets and
37 occupants; controls removing a sample or root interval, changing a
factor sign, changing a switching edge and corrupting a rational witness
are rejected. A further control coherently omits the load-bearing cubic
$P(t)$ from the projection: the standalone sample/root checker accepts
the truncated samples, but the composite symbolic gate rejects them.
Thus the standalone checker alone does not establish projection completeness.
These are finite computation checks, not formal
verification of the general proof or a new verification of the imported
classifications.  In particular the count $37$ is supported by the
projection and perturbation argument above, not by the observation that
one bounded search happened to find 37 rational points.

\begin{proof}[Proof of Lemma~\ref{col:finite}]
Every point of $U$ has the same factor signs as a generic point, by
Section~\ref{col:coverage}.  Sections~\ref{col:projection} and
\ref{col:basesamples} exhaust the generic root sheets and yield exactly
the displayed 37 strings.  The recipes of
Section~\ref{col:rationaltable} are rational admissible points with
each of those strings.  They also show that all 37 occur over the reals.
This proves both claims.
\end{proof}

\end{document}